\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[a4paper,textwidth=160mm,textheight=252mm,centering]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{solidink}{RGB}{55,72,87}
\definecolor{region}{RGB}{222,234,239}
\definecolor{accent}{RGB}{147,65,19}
\definecolor{sea}{RGB}{0,98,105}
\tikzset{body/.style={fill=solidink!21,draw=solidink,line width=.6pt},
 guide/.style={densely dashed,draw=solidink!85,thin},
 flow/.style={-{Stealth[length=1.8mm]},line width=.75pt,draw=sea},
 dim/.style={{Stealth[length=1.2mm]}-{Stealth[length=1.2mm]},thin,draw=accent}}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={YUANYANG HU},pdftitle={Bistable fronts around a compact obstacle with spectral fractional diffusion}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Om}{\overline\Omega}
\newcommand{\mathbox}[1]{\mathord{\vphantom{\int}#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Lip}{Lip}
\allowdisplaybreaks[2]
\date{1 January 2027}
\title[Fractional fronts around a compact obstacle]{Bistable fronts around a compact obstacle\\ with spectral fractional diffusion}
\author{YUANYANG HU}
\makeatletter
\renewcommand{\@setauthors}{%
  \par\addvspace{12pt}%
  \begingroup
    \centering
    \normalsize\authors\par
    \vspace{4pt}%
    \footnotesize
    SCHOOL OF MATHEMATICS AND STATISTICS, HENAN UNIVERSITY\par
    475004 KAIFENG, CHINA\par
  \endgroup
  \addvspace{12pt}%
}
\makeatother
\begin{document}
\begin{abstract}
We study a planar bistable wave passing a compact reflecting obstacle. For every spectral power $0<s<1$ of the Neumann Laplacian, the incoming wave determines a unique entire solution. The solution increases to a stationary state and is uniformly asymptotic to the product of this state and the original wave with its phase unchanged. The stationary state equals one for star-shaped and directionally convex obstacles. In a cavity we bound its squared $L^2$ norm by a power of the volume of the passages. At time $-T$ the supremum of the incoming error over compact obstacles in a fixed half-space has order $\min\{1,T^{1-2s}\}$ as $T\to\infty$.
\end{abstract}
\maketitle
\section{Introduction and main results}

If a planar wave passes a reflecting obstacle, does the front eventually occupy the same position as in free space? A related question concerns the region behind the front. The wave may go around a cavity while leaving the solution small inside it. For the Neumann reaction-diffusion equation, Berestycki, Hamel and Matano~\cite{BHM} answered both questions by identifying a stationary factor in the large-time profile. We study the same questions when diffusion is governed by a fractional power of the Neumann Laplacian.

For every compact obstacle, the front recovers its original phase for the full range of fractional powers. The stationary factor records the effect of the geometry near the obstacle. We estimate this factor in a cavity in terms of the volume of the passages leading into it. The size of the obstacle also matters in prescribing a wave in the distant past. By letting a ball increase to a half-space, we determine exactly which powers admit an estimate tending to zero uniformly in the obstacle.

\subsection*{The equation and the incoming wave}

Let $N\ge2$, write $x=(x_1,x')\in\R\times\R^{N-1}$ and set $e_1=(1,0,\ldots,0)$. Let $K$ be the closure of a bounded open set with smooth boundary. We assume that $\Omega=\R^N\setminus K$ is connected and choose the origin so that $K\subset\{x_1\ge0\}$. We include $K=\varnothing$. Write $\nu$ for the outer unit normal of $\Omega$, $B_r(z)$ for the open Euclidean ball of radius $r>0$ centred at $z$, and $B_r=B_r(0)$. We use $|\cdot|$ for Euclidean length and Lebesgue measure, and $\dist$ for Euclidean distance.

Let $H$ be the nonnegative self-adjoint operator in $L^2(\Omega)$ associated with the quadratic form $\int_\Omega|\nabla w|^2\,dx$ on $H^1(\Omega)$. We fix $0<s<1$ and put
\[
 \mathbox{A=H^s},\qquad T_r=e^{-rH},\qquad P_t=e^{-tA}
 \quad\text{for }r,t>0 .
\]
The operators $T_r$ form the Neumann heat semigroup. On bounded measurable functions we use its Markov extension. Let $S_t$ be a positive random variable with the Laplace transform below, and write $\E$ for expectation. Subordination gives
\begin{equation}\label{sub}
 P_t h=\E[T_{S_t}h],\qquad \E e^{-\lambda S_t}=e^{-t\lambda^s}
 \quad\text{for }\lambda\ge0,\ t>0 ,
\end{equation}
so the ordinary heat equation imposes reflection before the average over time is taken. For the semigroup formula for fractional powers and regularity of spectral Neumann problems, see \cite{CS,Gr,ST}.

Let $f\in C^1([0,1])$ satisfy
\begin{equation}\label{bist}
 f(0)=f(1)=0,\qquad f'(0)<0,\qquad f'(1)<0 .
\end{equation}
Put $F(r)=\int_0^r f(b)\,db$ for $0\le r\le1$. Let $D_s=(-\partial_z^2)^s$ have Fourier symbol $|\xi|^{2s}$ on the line, with Fourier phase $e^{-iz\xi}$. For bounded $h$ set $\langle D_s h,\zeta\rangle=\int_{\R}hD_s\zeta\,dz$ for $\zeta\in C_c^\infty(\R)$. The function $D_s\zeta$ is integrable by \eqref{kernel} below. Fix $c>0$ and a continuous $\phi$ satisfying
\begin{equation}\label{wave}
 \begin{gathered}
 D_s\phi-c\phi'=f(\phi),\qquad 0<\phi<1\quad\text{on }\R,\\
 \phi(-\infty)=1,\qquad \phi(+\infty)=0 .
 \end{gathered}
\end{equation}
We take the equation in distributions. The profile is strictly decreasing by Lemma~\ref{linewave}. We fix one of its translates throughout. The hypotheses include reactions with several intermediate zeros whenever \eqref{wave} holds. In the usual bistable case a wave exists if, for some $\theta\in(0,1)$,
\begin{equation}\label{simple}
 f<0\ \text{on }(0,\theta),\qquad f>0\ \text{on }(\theta,1),\qquad
 \int_0^1f(r)\,dr>0 .
\end{equation}
For the one-dimensional theory see Fife and McLeod~\cite{FM} for ordinary diffusion, and Achleitner and Kuehn~\cite{AK} and Gui and Zhao~\cite{GZ} for fractional diffusion. Lemma~\ref{waveexist} derives existence under \eqref{bist} and \eqref{simple} from the smooth wave theorem in \cite{GZ}.

We consider
\begin{equation}\label{pde}
 \partial_t u+Au=f(u)\quad\text{for }t\in\R,\ x\in\Omega .
\end{equation}
A solution of \eqref{pde} on a time interval $I$ is a bounded measurable function $u:I\times\Om\to[0,1]$ satisfying
\begin{equation}\label{mild}
 u(t,\cdot)=P_{t-a}u(a,\cdot)+\int_a^t P_{t-r}f(u(r,\cdot))\,dr
 \quad\text{for }a,t\in I,\ a<t .
\end{equation}
We write $u(t)=u(t,\cdot)$ and use the continuous representative for $t>\inf I$. At interior times the normal derivative vanishes and \eqref{pde} holds in the supremum norm, as proved in Section~\ref{sec:incoming}. A solution is entire if $I=\R$ and stationary if it is independent of $t$. We prescribe the incoming wave by
\begin{equation}\label{incoming}
 \lim_{t\to-\infty}\sup_{x\in\Om}|u(t,x)-\phi(x_1-ct)|=0 .
\end{equation}

The first theorem also concerns unbounded obstacles when $1/2<s<1$. In that case we allow any closed $K\subset\{x_1\ge0\}$ with connected complement and uniformly smooth boundary. In charts of a common radius, $\Omega$ lies on one side of a smooth graph whose derivatives of each order have uniform bounds.

\begin{theorem}\label{entire}
Under \eqref{bist} and \eqref{wave}, exactly one entire solution $u$ satisfies \eqref{incoming}. It satisfies $0<u<1$ and $\partial_tu>0$ on $\R\times\Om$. For each compact $K$ the error in \eqref{incoming} is $O_K(|t|^{-2s})$ as $t\to-\infty$. For $1/2<s<1$ there are constants $C,T_*>0$ depending only on $N,s,f,c,\phi$ such that, for every obstacle specified above,
\begin{equation}\label{past}
 \sup_{x\in\Om}|u(t,x)-\phi(x_1-ct)|\le C|t|^{1-2s}
 \quad\text{for }t\le-T_* .
\end{equation}
\end{theorem}

Since $u$ is increasing in time and bounded above by one, we may set
\begin{equation}\label{v}
 v(x)=\lim_{t\to\infty}u(t,x)\quad\text{for }x\in\Om .
\end{equation}
The limit is locally uniform. Among all stationary solutions $w$ satisfying
\begin{equation}\label{left}
 \lim_{r\to\infty}\sup_{x\in\Om,\ x_1<-r}|1-w(x)|=0 ,
\end{equation}
$v$ is the least one in pointwise order. We prove these assertions together with Theorem~\ref{entire}.

\subsection*{The phase and the state behind the front}
We now take $K$ compact. The following two limits describe the effect of the obstacle near the moving front and in a fixed neighbourhood of $K$.

\begin{theorem}\label{recovery}
Under the hypotheses of Theorem~\ref{entire}, the stationary solution $v$ satisfies $0<v\le1$ and $v(x)\to1$ as $|x|\to\infty$. With the translate fixed in \eqref{incoming},
\begin{equation}\label{product}
 \begin{gathered}
 \lim_{t\to\infty}\sup_{x\in\Om}|u(t,x)-v(x)\phi(x_1-ct)|=0,\\
 \lim_{r\to\infty}\sup_{\substack{t\in\R,\ x\in\Om\\ |x|\ge r}}
       |u(t,x)-\phi(x_1-ct)|=0 .
 \end{gathered}
\end{equation}
Moreover,
\[
 \lim_{r\to\infty}\left(
 \sup_{\substack{t\in\R,\ x\in\Om\\ x_1-ct\le-r}}|u(t,x)-v(x)|
 +\sup_{\substack{t\in\R,\ x\in\Om\\ x_1-ct\ge r}}u(t,x)\right)=0 .
\]
\end{theorem}

At a point $x$, it is natural to measure the progress of the front as a fraction of the limiting value $v(x)$. For $t\in\R$ and $0<\alpha<1$ put
\[
 \Gamma_t=\{x\in\Om:x_1=ct\},\qquad
 E_\alpha(t)=\{x\in\Om:u(t,x)=\alpha v(x)\},\qquad
 z_\alpha=\phi^{-1}(\alpha).
\]
Let $d_\Omega(x,y)$ be the infimum of the lengths of rectifiable curves in $\Om$ joining $x$ and $y$. For nonempty $A_1,A_2\subset\Om$ write $d_\Omega(x,A_i)=\inf_{y\in A_i}d_\Omega(x,y)$ and put
\[
 \begin{aligned}
 d_\Omega(A_1,A_2)&=\inf_{x\in A_1}d_\Omega(x,A_2),\\
 d_H^\Omega(A_1,A_2)&=\max\Big\{\sup_{x\in A_1}d_\Omega(x,A_2),
                                    \sup_{x\in A_2}d_\Omega(x,A_1)\Big\}.
 \end{aligned}
\]
For closed sets $d_H^\Omega$ is the Hausdorff distance associated with $d_\Omega$. We use the notion of a transition front of Berestycki and Hamel~\cite{BH}.

\begin{corollary}\label{levels}
The solution $u$ is an almost-planar transition front from $0$ to $v$ with global mean speed $c$. More precisely, the last limit in Theorem~\ref{recovery} holds with $x_1-ct$ replaced by $\operatorname{sgn}(x_1-ct)d_\Omega(x,\Gamma_t)$, and
\[
 d_\Omega(\Gamma_t,\Gamma_r)=c|t-r|\quad\text{for }t,r\in\R .
\]
For every closed interval $I\subset(0,1)$,
\begin{equation}\label{frontloc}
 \lim_{t\to\pm\infty}\sup_{\alpha\in I}
 d_H^\Omega\big(E_\alpha(t),\Gamma_{t+z_\alpha/c}\big)=0 .
\end{equation}
For every $x\in\Om$ and $\alpha\in I$ the equation $u(t,x)=\alpha v(x)$ has a unique solution in time. At that time $ct=x_1-z_\alpha+o(1)$ as $|x|\to\infty$, uniformly for $\alpha\in I$. Moreover $|x_1-ct|$ is bounded on $E_\alpha(t)$ uniformly in $t\in\R$ and $\alpha\in I$.
\end{corollary}

How much information at a finite time suffices to determine the phase? Let $t_i\in\R$, let $U$ solve \eqref{pde} for $t\ge t_i$ and write $b_+=\max(b,0)$ for $b\in\R$. Define
\[
 D_U(t)=\lim_{R\to\infty}\operatorname*{ess\,sup}_{x\in\Omega,\ |x|\ge R}
       |U(t,x)-\phi(x_1-ct)|\quad\text{for }t\ge t_i .
\]
For $t>t_i$ the essential supremum agrees with the supremum on the closure. The condition
\begin{equation}\label{tailcondition}
 \inf_{t\ge t_i}D_U(t)=0
\end{equation}
allows the time of approximation and the exceptional ball to depend on the accuracy, as in \cite[Theorem~7.1]{BHM}.

\begin{theorem}\label{finite}
Assume \eqref{tailcondition}. For every compact $Q\subset\Om$ one has
\[
 \lim_{t\to\infty}\sup_{x\in Q}(v(x)-U(t,x))_+=0,\qquad
 \lim_{R\to\infty}\limsup_{t\to\infty}\sup_{\substack{x\in\Om\\|x|\ge R}}
 |U(t,x)-\phi(x_1-ct)|=0 .
\]
If $U(t,\cdot)$ converges locally uniformly to $w$, then $w$ is stationary and
\[
 \lim_{t\to\infty}\sup_{x\in\Om}|U(t,x)-w(x)\phi(x_1-ct)|=0 .
\]
In particular, $U(t,\cdot)$ converges uniformly to the moving planar wave if $v\equiv1$ or if $U(t,x_*)\to1$ at some $x_*\in\Om$.
\end{theorem}

\subsection*{Complete invasion and the effect of a cavity}
We say that invasion is complete if $v\equiv1$. For $z_0\in\R^N$, a unit vector $e\in\R^N$ and $a_0\in\R$, consider
\begin{equation}\label{geom}
 d_1(x)=|x-z_0|,\qquad d_2(x)=|x\cdot e-a_0|\quad\text{for }x\in\R^N .
\end{equation}
We call $K$ star-shaped about $z_0\in K$ if $[z_0,x]\subset K$ for every $x\in K$. We say that $K$ is directionally convex with respect to the plane $x\cdot e=a_0$ if each line parallel to $e$ meets $K$ in the empty set or in a closed interval containing the intersection of that line with the plane. Degenerate intervals are allowed.

For the stationary assertion we allow any Lipschitz function $f$ on $[0,1]$. With $F$ as above we assume
\begin{equation}\label{potential}
 f(0)=f(1)=0,\qquad F(1)>F(r)\quad\text{for }0\le r<1 .
\end{equation}

\begin{theorem}\label{complete}
Suppose that $f$ is Lipschitz on $[0,1]$ and satisfies \eqref{potential}. Let $w$ be a stationary solution with $w(x)\to1$ as $|x|\to\infty$. If the parameters in \eqref{geom} can be chosen so that
\[
 (x-z_0)\cdot\nu(x)\le0\ \text{for every }x\in\partial\Omega
 \quad\text{or}\quad (x\cdot e-a_0)e\cdot\nu(x)\le0\ \text{for every }x\in\partial\Omega ,
\]
then $w\equiv1$. Under \eqref{bist} and \eqref{wave}, invasion is complete if $K$ is star-shaped or directionally convex with respect to a plane.
\end{theorem}

By \eqref{potid} below, \eqref{bist} and \eqref{wave} imply \eqref{potential}. For a star-shaped or directionally convex obstacle, Theorems~\ref{recovery} and \ref{complete} therefore give uniform convergence to the same planar wave as $t\to\pm\infty$. A cavity with a narrow entrance leads to a different stationary state.

Assume \eqref{bist} and \eqref{wave}. Fix $0<r_-<r_+$ and $z_*\in\R^N$ with $z_{*,1}>r_+$. Write $r=|x-z_*|$ and $D=B_{r_-}(z_*)$. For each $\varepsilon>0$ let $K_\varepsilon$ be a smooth compact obstacle with connected exterior $\Omega_\varepsilon=\R^N\setminus K_\varepsilon$. Assume
\begin{equation}\label{annuli}
 K_\varepsilon\subset\{r_-\le r\le r_+\},\qquad
 U_\varepsilon=\Omega_\varepsilon\cap\{r_-<r<r_+\},\qquad
 |U_\varepsilon|\to0\quad\text{as }\varepsilon\downarrow0 .
\end{equation}
If $U_\varepsilon$ is confined to a cylinder of radius $2\varepsilon$, then $|U_\varepsilon|=O(\varepsilon^{N-1})$. The condition in \eqref{annuli} also permits several passages in different directions. For a smooth example, take $z_*=3e_1$, $r_-=1$ and $r_+=2$, and set
\begin{equation}\label{shell}
 K_\varepsilon=\left\{x:1\le r\le2,\quad
 (r-1)(2-r)\left(1-\frac{x_1-3}{r}\right)\ge\varepsilon^2\right\}
 \quad\text{for }0<\varepsilon<1/\sqrt2 .
\end{equation}
In \eqref{shell} the only positive critical value of the product is $1/2$. Indeed the radial factor is critical at $3/2$, and the angular factor is critical at the two poles. Thus $\partial K_\varepsilon$ is smooth. Each ray from $z_*$ meets $K_\varepsilon$ in an interval or misses it. The ray in direction $e_1$ connects the cavity to the unbounded component. Hence $\Omega_\varepsilon$ is connected, and \eqref{annuli} follows by dominated convergence. For any family in \eqref{annuli} let $u_\varepsilon$ and $v_\varepsilon$ denote the functions in \eqref{incoming} and \eqref{v} on $\Omega_\varepsilon$.

\begin{theorem}\label{cavity}
For all sufficiently small $\varepsilon>0$ one has $0<v_\varepsilon<1$ throughout $\overline{\Omega_\varepsilon}$ and
\[
 \sup_{t\in\R}\int_D u_\varepsilon(t,x)^2\,dx
 =\int_D v_\varepsilon^2\,dx\le C|U_\varepsilon|^{\min(1,2s)} .
\]
Here $C$ is independent of $\varepsilon$. As $\varepsilon\downarrow0$, $v_\varepsilon\to0$ locally uniformly in $D$.
\end{theorem}

The stationary construction uses the inequalities for $F$ and the stability of the two end states. It gives a solution for each family in \eqref{annuli}.

\begin{theorem}\label{staticcavity}
Let $0<s<1$ and let $f\in C^1([0,1])$ satisfy \eqref{bist} and \eqref{potential}. For every sufficiently small $\varepsilon$ there is a stationary solution $w_\varepsilon$ on $\Omega_\varepsilon$ with $0<w_\varepsilon<1$, $w_\varepsilon(x)\to1$ as $|x|\to\infty$, and
\[
 \int_D w_\varepsilon^2\,dx\le C|U_\varepsilon|^{\min(1,2s)} .
\]
Moreover $w_\varepsilon\to0$ locally uniformly in $D$ as $\varepsilon\downarrow0$.
\end{theorem}

Figure~\ref{figgeom} illustrates the two segment conditions and the annular region in \eqref{annuli}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[body] plot[smooth cycle,samples=125,domain=0:357] (\x:{1.28+.29*cos(5*\x)});
 \fill (0,0) circle (1.3pt) node[below left] {$z_0$};
 \draw[sea,line width=.85pt] (0,0) to (36:.99);
 \fill[sea] (36:.99) circle(1.25pt) node[above right] {$x$};
 \draw[-{Stealth[length=1.6mm]},accent] (36:.99) to (36:.41);
 \node[accent] at (.32,.64) {$\nu$};
 \node at (0,-2.03) {(a) Star-shaped $K$};
 \begin{scope}[shift={(4.95,0)}]
 \draw[body] (0,1.5) .. controls (1.75,1.5) and (1.85,.85) .. (1,.38)
 .. controls (.37,.06) and (.87,-.35) .. (1.23,-.68)
 .. controls (2,-1.36) and (.67,-1.55) .. (0,-1.55)
 .. controls (-1.8,-1.55) and (-1.56,-.71) .. (-.9,-.43)
 .. controls (-.15,-.12) and (-.63,.35) .. (-1.09,.58)
 .. controls (-1.71,.87) and (-1.36,1.5) .. (0,1.5) to cycle;
 \draw[guide] (0,-1.71) to (0,1.74) node[above] {$x\cdot e=a_0$};
 \draw[sea,line width=.9pt] (-.9,-.43) to (.93,-.43);
 \fill[sea] (0,-.43) circle(1.35pt);
 \draw[flow] (-1.6,1.69) to (-.79,1.69);
 \node[sea] at (-1.20,1.91) {$e$};
 \node at (0,-2.03) {(b) Directionally convex $K$};
 \end{scope}
 \begin{scope}[shift={(9.9,0)}]
 \fill[region] (0,0) circle(.83);
 \draw[guide] (0,0) circle(1.66);
 \draw[guide] (0,0) circle(.83);
 \draw[body] (15:1.66) arc[start angle=15,end angle=345,radius=1.66]
 .. controls (1.63,-.09) and (.92,-.11) .. (-22:.83)
 arc[start angle=-22,end angle=-338,radius=.83]
 .. controls (.92,.11) and (1.63,.09) .. (15:1.66) to cycle;
 \node at (-1.22,0) {$K_\varepsilon$};
 \node[sea] at (0,-.33) {$D$};
 \fill (0,0) circle(1.2pt);
 \draw[thin] (0,0) to (124:1.66);
 \node at (-.89,.70) {$r_+$};
 \draw[thin] (0,0) to (43:.83);
 \node at (.48,.09) {$r_-$};
 \draw[accent] (1.20,0) to (1.76,.64) node[above] {$U_\varepsilon$};
 \node at (0,-2.03) {(c) A passage into $D$};
 \end{scope}
\end{tikzpicture}
\caption{The segments in (a) and (b) lie in the obstacle. The normal $\nu$ points out of $\Omega$. In (c) the annulus between the dashed circles contains the obstacle and the open passage.}
\label{figgeom}
\end{figure}

\subsection*{Dependence on the obstacle}
For a fixed compact $K$, Theorem~\ref{entire} gives an error of order at most $|t|^{-2s}$ in the past. To ask for a bound independent of $K$, let $\mathcal K$ be the class of compact obstacles specified at the beginning of this section, and let $\mathcal B\subset\mathcal K$ consist of the closed balls of positive radius. Write $u_K$ for the solution of Theorem~\ref{entire} on $\R^N\setminus K$. For a solution $U$ on a domain $\Omega$ define
\[
 \mathcal E_\Omega(U,t)=
 \operatorname*{ess\,sup}_{x\in\Omega}|U(t,x)-\phi(x_1-ct)|,\qquad
 d_s(T)=\min\{1,T^{1-2s}\}\quad\text{for }T\ge1 ,
\]
where $t$ belongs to the interval of definition of $U$. Set $\Pi=\{x\in\R^N:x_1<0\}$.

\begin{theorem}\label{uniformorder}
Under \eqref{bist} and \eqref{wave} there are constants $c_*,C^*>0$ and $T_0\ge1$, depending only on $N,s,f,c,\phi$, such that
\begin{equation}\label{sharpballs}
 \begin{aligned}
 c_*d_s(T)&\le \sup_{K\in\mathcal B}\mathcal E_{\R^N\setminus K}(u_K,-T)\\
 &\le\sup_{K\in\mathcal K}\mathcal E_{\R^N\setminus K}(u_K,-T)
 \le C^*d_s(T)\quad\text{for }T\ge T_0 .
 \end{aligned}
\end{equation}
For every $T\ge T_0$ and every solution $U$ on $[-T,-T/2]$ in $\Pi$ with spectral Neumann diffusion,
\begin{equation}\label{sharpflat}
 \max\{\mathcal E_\Pi(U,-T),\mathcal E_\Pi(U,-T/2)\}\ge c_*d_s(T).
\end{equation}
\end{theorem}

Thus $s>1/2$ is exactly the range in which the incoming error tends to zero uniformly over $\mathcal K$. For $s\le1/2$, \eqref{sharpflat} gives a positive lower bound on the limit superior of the error in the half-space as $t\to-\infty$.

\subsection*{Background and main estimates}
The influence of a narrow passage on stationary solutions already appears in Matano's work on bounded domains~\cite[Theorem~6.2 and Corollary~6.3]{Mat}. For a compact obstacle, Berestycki, Hamel and Matano~\cite{BHM} related the long-time behaviour of the incoming wave to an exterior Neumann problem. They proved complete invasion for star-shaped and directionally convex obstacles and constructed an obstacle enclosing a cavity where invasion is incomplete. Bouhours~\cite{Bou} studied the persistence of the exterior Liouville property under smooth perturbations.

For local diffusion in exterior domains, Guo, Hamel and Sheng~\cite{GHS} identified the global mean speed of bistable transition fronts, and Jia and Wang~\cite{JW} proved stability of entire solutions issuing from planar waves. For spatially periodic reactions, Jia, Sheng and Wang~\cite{JSW} and Shi and Li~\cite{SL} studied entire solutions issuing from pulsating fronts. Jia and Bu~\cite{JB} studied their stability. Under complete propagation, Sheng~\cite{ShengA} proved convergence to the original pulsating front.

For integral dispersal, Brasseur, Coville, Hamel and Valdinoci~\cite{BCHV} proved exterior Liouville theorems. Brasseur and Coville~\cite{BCcounter} constructed a nonconstant stationary solution for a suitable obstacle. Brasseur and Coville~\cite{BC} and Qiao, Li and Sun~\cite{QLS} studied the evolution and recovery of planar fronts. Coville~\cite{Cov} proved Liouville results for the regional fractional Laplacian outside a convex obstacle. For the spectral power in \eqref{sub}, the Neumann heat kernel determines how the obstacle enters the equation.

The main estimate for a compact obstacle is \eqref{extsub}. For bounded data of norm at most one, the difference between the reflected and free fractional heat evolutions at time $h$ is at most $C_K h |x|^{-(N-1+2s)}$ for large $|x|$. Since $N-1+2s>1$, this bound is integrable along the path of the front away from the obstacle. A displacement of the wave near the obstacle must also decay. In Section~\ref{sec:phase} we spread this displacement in a transverse direction. The kernel obtained by integrating against $-\phi'$ has a finite transverse second moment for $s>1/2$. For $s\le1/2$ we estimate the second differences directly. At $s=1/2$ the truncated second moment grows logarithmically.

In their study of perforated walls, Berestycki, Hamel and Matano~\cite{Wall} derived monotonicity in time from the incoming condition. We use their time comparison in \eqref{damped}. The construction for one-sided obstacles and the comparison in a ball also enter the companion paper~\cite{CompW}. We give the details here because both estimates are needed for compact obstacles.

\section{The incoming solution}\label{sec:incoming}

For a real-valued function $h$ write $h_+=\max(h,0)$ and $h_-=(-h)_+$. Unless a set is specified, norms refer to the spatial domain of the function. Constants denoted by $C$ may change from line to line. A superscript $0$ on a semigroup denotes free space in the dimension of its argument. We use $\ind_E$ for the indicator of a set $E$.

\subsection*{Heat estimates and comparison}
The Neumann heat kernel is symmetric and positive on a connected smooth domain. The heat semigroup preserves constants, regularises bounded data up to the boundary for positive time and converges locally to continuous initial data. These facts follow from the Neumann form construction, local parabolic regularity and the strong maximum principle with the boundary point lemma. We use the form and heat kernel results of \cite{Ouh} and the local estimates of \cite[Chapter~IV]{LSU}. For later use we give the comparison argument on unbounded domains. For a bounded weak heat subsolution $w$ with nonpositive initial value and outward normal derivative at most zero, take
$\omega(x)=e^{-\sqrt{1+|x|^2}}$ and $\chi_j(x)=\chi_0(x/j)$, where $\chi_0$ is smooth, equals one on $B_1$, vanishes outside $B_2$ and takes values in $[0,1]$. Testing with $(\omega\chi_j)^2w_+$ gives
\begin{equation}\label{weighted}
 \tfrac12 \tfrac{d}{dr}\|\omega\chi_j w_+\|_2^2+
 \|\nabla(\omega\chi_j w_+)\|_2^2
 \le 2\|\omega\chi_j w_+\|_2^2+Cj^{-2}\|\omega w_+\|_2^2\quad\text{for a.e. }r>0 .
\end{equation}
Indeed, the right side bounds $\|w_+\nabla(\omega\chi_j)\|_2^2$. One may average in time first and use the local $L^2$ initial trace. Gronwall's inequality and $j\to\infty$ give comparison. This proves conservation by comparing the solution from data one with the constant one. The same proof applies to differences with bounded weighted $L^2$ norm on finite time intervals.

By subordination \cite{SSV}, \eqref{sub} agrees on $L^2$ with spectral calculus and transfers positivity and conservation to $P_t$. We shall use
\begin{equation}\label{gen}
 Ah=\frac{s}{\Gamma(1-s)}\int_0^\infty(h-T_r h)\,\frac{dr}{r^{1+s}}\quad\text{on }\Om .
\end{equation}
For bounded $C^2$ functions $h$ with bounded first and second derivatives and $\partial_\nu h=0$, the integral converges uniformly since $\|T_rh-h\|_\infty\le r\|\Delta h\|_\infty$. This estimate follows by heat comparison. Let $\mathcal X_T$ be the closed subspace of $L^\infty(\Omega)$ consisting of all $h$ with $\|T_rh-h\|_\infty\to0$ as $r\downarrow0$. Both semigroups are strongly continuous on $\mathcal X_T$, the second by \eqref{sub}. We verify \eqref{gen} there for $h$ with $\|T_rh-h\|_\infty=O(r)$.

Indeed, let $\mu_t$ denote the law of $S_t$. The finite measures $t^{-1}(1-e^{-r})\mu_t(dr)$ converge weakly as $t\downarrow0$ to
\[
 \frac{s}{\Gamma(1-s)}(1-e^{-r})r^{-1-s}\,dr\quad\text{on }[0,\infty).
\]
By \eqref{sub} their Laplace transforms converge to $(\lambda+1)^s-\lambda^s$, the transform of this measure, including at $\lambda=0$. The quotient $(h-T_rh)/(1-e^{-r})$ is bounded in norm and norm-continuous for $r>0$. On a compact interval away from zero it can be approximated uniformly by finite sums of fixed vectors times continuous scalar functions. The limiting measure has no atom at zero, so truncation at both ends proves convergence of $(h-P_t h)/t$ in norm to \eqref{gen}. In $\R^n$ the formula gives the free operator $A_0$ as
\begin{equation}\label{kernel}
 A_0h(x)=\frac{C_{n,s}}2\int_{\R^n}
 \frac{2h(x)-h(x+z)-h(x-z)}{|z|^{n+2s}}\,dz\quad\text{for }x\in\R^n,\qquad
 C_{n,s}=\frac{4^s s\Gamma(n/2+s)}{\pi^{n/2}\Gamma(1-s)} .
\end{equation}
This follows by integration of the Gaussian kernel. The free gradient estimate is
\begin{equation}\label{smooth}
 \|\nabla P_t^0h\|_\infty\le C t^{-1/(2s)}\|h\|_\infty
 \quad\text{for }t>0 .
\end{equation}
The Gaussian gradient has $L^1$ norm $Cr^{-1/2}$. The required moment follows by integrating the Laplace transform. Indeed,
\[
 \E S_t^{-a}=\frac{1}{\Gamma(a)}\int_0^\infty\lambda^{a-1}e^{-t\lambda^s}\,d\lambda
 =\frac{\Gamma(a/s)}{s\Gamma(a)}t^{-a/s}\quad\text{for }a>0.
\]

\begin{lemma}\label{remotelemma}
If $B_d(x)\subset\Omega$ and $h$ is bounded on $\R^N$, then
\begin{equation}\label{remote}
 |P_t(h|_\Omega)(x)-P_t^0h(x)|\le C t d^{-2s}\|h\|_\infty
 \quad\text{for }t>0 .
\end{equation}
Also $P_t\ind_{\Omega\setminus B_d(x)}(x)\le Ct d^{-2s}$. The constants depend only on $N,s$.
\end{lemma}
\begin{proof}
For ordinary heat, the difference in $B_d(x)$ has zero initial trace and lateral values bounded by $2\|h\|_\infty$. Compare both signs with $2\|h\|_\infty(|z-x|^2+2Nr)/d^2$ at $(r,z)$ in the ball, first decreasing $d$ slightly. At the centre the resulting bound is $C\|h\|_\infty\min(1,r/d^2)$. The same argument applies to the second assertion. Since $\min(1,b)\le(1-e^{-b})/(1-e^{-1})$ for $b\ge0$, \eqref{sub} bounds the average by $C(1-e^{-td^{-2s}})\le Ct d^{-2s}$.
\end{proof}

For comparison and for the energy functional we now extend $f$ linearly on each exterior ray, with slopes $f'(0)$ and $f'(1)$. Use $F(r)=\int_0^r f(b)\,db$ also for $r\notin[0,1]$. Set $L=1+\|f'\|_\infty$ and $G(r)=Lr+f(r)$ for $r\in\R$. Choose $0<\delta<1/6$ and $\kappa>0$ so that
\begin{equation}\label{ends}
 f'(r)\le-4\kappa\quad\text{for }r\in[-3\delta,3\delta]\cup[1-3\delta,1+3\delta].
\end{equation}
By the semigroup property and Fubini's theorem, \eqref{mild} is equivalent to
\begin{equation}\label{damped}
 u(t,\cdot)=e^{-L(t-a)}P_{t-a}u(a,\cdot)
    +\int_a^t e^{-L(t-r)}P_{t-r}G(u(r,\cdot))\,dr\quad\text{for }a,t\in I,\ a<t .
\end{equation}
Picard iteration on finite intervals gives a unique solution for each bounded initial value in $[0,1]$. Since $G$ is increasing, comparison follows from the positive part of the difference in \eqref{damped} and Gronwall's inequality. It applies also to subsolutions and supersolutions defined by the corresponding integral inequalities. For smooth functions in \eqref{gen} these follow by integrating the differential inequalities. In particular, the constants zero and one bound the solution.

Suppose that $U$ and $V$ are respectively a subsolution and a supersolution on $[a,b]$, and wherever $U>V$ their values belong to the same one of the two intervals in \eqref{ends}. Then $G(U)-G(V)\le(L-\kappa)(U-V)_+$. It follows from \eqref{damped} that
\begin{equation}\label{decayorder}
 \|(U-V)_+(t,\cdot)\|_\infty
 \le e^{-\kappa(t-a)}\|(U-V)_+(a,\cdot)\|_\infty
 \quad\text{for }a\le t\le b .
\end{equation}
We shall also use the resolvent $\mathcal S=\int_0^\infty e^{-Lt}P_t\,dt$. By \eqref{damped}, stationarity is equivalent to $w=\mathcal S G(w)$. The converse follows by splitting the integral at time $t$.

\subsection*{Regularity at a reflecting boundary}
At positive elapsed times a solution of \eqref{mild} has a continuous spatial gradient on $\Om$ and satisfies $\partial_\nu u=0$. For $2s>1$ it has continuous second derivatives as well. The constants below may depend on the uniform charts. Write $\|h\|_{C^0}=\|h\|_\infty$ and use the bounded H\"older norms for $0<\beta\le1$, taking the Lipschitz norm for $\beta=1$. The notation $C_b^{1,\alpha}$ denotes bounded $C^1$ functions with bounded, uniformly $\alpha$-H\"older continuous first derivatives.

The interior and homogeneous Neumann estimates for heat solutions \cite[Chapter IV]{LSU}, on cylinders of radius comparable to $\min(1,\sqrt r)$ and below the chart radius, give
\begin{equation}\label{heatsecond}
 \|\nabla^j T_rh\|_\infty\le C(1+r^{-(j-\beta)/2})\|h\|_{C^\beta}
 \quad\text{for }r>0,\ j=1,2,\ 0\le\beta\le1 .
\end{equation}
For $\beta=0$ this follows directly by rescaling. To verify the gain for $\beta>0$, use the uniform exterior sphere condition in the form
$(y-x)\cdot\nu(y)\ge-C|y-x|^2$ for $x\in\Om$, $y\in\partial\Omega$. Let $\xi$ be a bounded smooth cutoff of the inward distance agreeing with it in a collar of the boundary and constant away from that collar. Take $\xi=0$ in free space. Then
$B_x(y)=e^{A_1(\|\xi\|_\infty-\xi(y))}|y-x|^2$ satisfies $\partial_\nu B_x\ge0$ and $\Delta B_x\le C_1(1+B_x)$ for suitable $A_1,C_1$. Compare $T_r\min(|\cdot-x|^2,n)$ with $e^{C_1r}(1+B_x)-1$ by \eqref{weighted}. Evaluation at $x$ and monotone convergence give $T_r(|\cdot-x|^2)(x)\le Cr$ for $0<r\le1$. Consequently
$\|T_rh-h\|_\infty\le Cr^{\beta/2}\|h\|_{C^\beta}$. On the cylinder centred at $x$, subtract $h(x)$ and use this bound and the spatial modulus of $h$ in the rescaled estimates. This proves \eqref{heatsecond}.

The same estimates give $\|T_rh\|_{C^\beta}\le C\|h\|_{C^\beta}$ for $0<\beta\le1$. For distances below $\sqrt r$ and the chart radius, integrate the gradient along a path of length comparable to the distance. For larger distances use the approximation just proved or the supremum bound. Interpolating the two spatial moduli and averaging by \eqref{sub} yields
\[
 \|P_t h\|_{C^\gamma}\le Ct^{-(\gamma-\beta)/(2s)}\|h\|_{C^\beta}
 \quad\text{for }0<t\le1,\quad 0\le\beta<\gamma\le1 .
\]
Starting at $\beta=0$, apply this estimate to \eqref{mild} on successively shorter time intervals with increments $\gamma-\beta<2s$. Since $f$ is Lipschitz, after finitely many steps we obtain a uniform Lipschitz bound away from the initial time. In the last step \eqref{heatsecond} permits differentiation under the integral, so the gradient is continuous and the normal derivative vanishes. If $2s>1$, take $\beta=1$ and $j=2$ in \eqref{heatsecond}. The singular factor after averaging is $t^{-1/(2s)}$, which is integrable. This proves the assertion on second derivatives.

We next verify that the integral in \eqref{gen} converges in norm for $u(t)$ at every positive elapsed time. Fix
$\max(0,2s-1)<\alpha<\min(1,2s)$. Write $\|g\|_{C^{0,1}}=\|g\|_\infty+\Lip(g)$ for bounded Lipschitz $g$. It follows from \eqref{sub} and \eqref{heatsecond} that
\[
 \begin{aligned}
 \|\Delta T_rP_\tau g\|_\infty
 &\le C\big(1+\min\{r^{-1/2},\tau^{-1/(2s)}\}\big)\|g\|_{C^{0,1}}\\
 &\le C r^{-(1-\alpha)/2}\tau^{-\alpha/(2s)}\|g\|_{C^{0,1}}
       \quad\text{for }0<r,\tau\le1 .
 \end{aligned}
\]
Indeed, the first inequality follows by averaging $(r+S_\tau)^{-1/2}$. Choose $0<d\le1$ with $t-d>\inf I$. The spatial Lipschitz norms of $u$ and $f(u)$ are bounded on $[t-d,t]$. Applying $\Delta T_r$ to \eqref{mild} with $a=t-d$ and using $\alpha<2s$, we obtain
\[
 \|\Delta T_r u(t)\|_\infty\le C_d r^{-(1-\alpha)/2},
 \qquad \|T_r u(t)-u(t)\|_\infty\le C_d r^{(1+\alpha)/2}
 \quad\text{for }0<r\le1 .
\]
The second estimate follows by integration from zero. Since $(1+\alpha)/2>s$, we may apply \eqref{gen} to $T_\eta u(t)$ and let $\eta\downarrow0$. The identity
$(I-T_r)T_\eta u(t)=T_\eta(I-T_r)u(t)$ gives an integrable majorant. Closedness of the generator on $\mathcal X_T$ now gives the formula for $u(t)$. By Lemma~\ref{time} and \eqref{mild},
\[
 Au(t)=\lim_{h\downarrow0}\frac{u(t)-P_hu(t)}h
       =f(u(t))-\partial_tu(t)
       \quad\text{in the supremum norm for }t\in\operatorname{int}I .
\]

\subsection*{The wave on the line}

\begin{lemma}\label{linewave}
Let $0<s<1$ and $c\in\R$. Every continuous profile $\phi$ taking values in $(0,1)$ and satisfying the equation and end conditions in \eqref{wave} in the sense of distributions belongs to $C^{1,\alpha}(\R)$ for $0<\alpha<\min(1,2s)$. The speed is unique and the profile is unique up to translation. Moreover,
\begin{equation}\label{wavebounds}
 \begin{gathered}
 c\int_{\R}|\phi'|^2\,dz=F(1),\qquad
 0<-\phi'(z)\le C(1+|z|)^{-1-2s}\quad\text{for }z\in\R,\\
 \phi(z)+1-\phi(-z)\le Cz^{-2s}\quad\text{for }z\ge1 .
 \end{gathered}
\end{equation}
For $1/2<s<1$ the second derivative is bounded and uniformly continuous, and $|\phi''(z)|\le C(1+|z|)^{-1-2s}$ for $z\in\R$.
\end{lemma}
\begin{proof}
The end limits make $\phi$ uniformly continuous. Mollify the distributional equation in space and apply \eqref{gen} to the smooth translates with the mollified forcing. Uniform convergence yields the free mild formula for $\phi(x-ct)$. Conversely, testing the mild formula against smooth compactly supported functions gives the distributional equation, since the difference quotients of the free semigroup converge on such tests in $L^1$ by \eqref{kernel} and the semigroup identity.

We first compare $\phi(z+b)$ with $\phi(z)$. For large $b>0$ every point where the former is larger has both values in a common interval of \eqref{ends}. Indeed, $\phi$ is close to one on the left, the translate is small on the right, and on each fixed compact interval the translate tends uniformly to zero. By \eqref{decayorder} applied from arbitrarily early times, $\phi(z+b)\le\phi(z)$ for every $z$.

Decrease $b$ while retaining the order for all larger shifts. At a positive limiting shift, contact at any point forces equality everywhere by the strictly positive kernel in \eqref{damped}, contrary to the distinct end limits. Strict order on a large compact interval persists for slightly smaller shifts and \eqref{decayorder} again rules out violations in the tails. Thus $\phi$ is nonincreasing.

For $h>0$ put $\rho_h(z)=(\phi(z)-\phi(z+h))/h$. By monotonicity and the end limits, $\|\rho_h\|_1=1$. Write $k_t$ for the free fractional heat kernel on the line. In the mild formula for the difference of the two waves over one unit of time, the reaction difference is at most $\|f'\|_\infty$ times the difference of the values. Iteration and the semigroup law yield
\begin{equation}\label{waveLip}
 0\le\rho_h(z)\le e^{\|f'\|_\infty}(P_1^0\rho_h)(z+c)
 \le e^{\|f'\|_\infty}\|k_1\|_\infty
 \quad\text{for }z\in\R,\ h>0 .
\end{equation}
The last norm is finite by Fourier inversion. This proves a Lipschitz bound independent of $c$. The weak derivative $\rho=-\phi'$ now satisfies
\[
 \rho(z)=(P_1^0\rho)(z+c)
     +\int_0^1(P_t^0(f'(\phi)\rho))(z+ct)\,dt
 \quad\text{for almost every }z\in\R
\]
by distributional differentiation and the chain rule. By \eqref{smooth},
\[
 \|k_t(\cdot+h)-k_t\|_1
 \le C\min(1,|h|t^{-1/(2s)})\le C|h|^\alpha t^{-\alpha/(2s)}
 \quad\text{for }h\in\R,\ t>0 .
\]
Since $\alpha<2s$, the formula gives a uniformly $\alpha$-H\"older continuous representative of $\rho$, with bound depending only on $s,\alpha,\|f'\|_\infty$. The differentiated formula with damping $L$ gives $\rho(z)\ge e^{-L}(P_1^0\rho)(z+c)>0$. For $2s>1$ we can differentiate once more on the kernels, since $\|k_t'\|_1\le Ct^{-1/(2s)}$ is integrable at zero. Uniform continuity follows by truncating the time integral near zero and using continuity of translations in $L^1$.

Choose $\alpha$ also satisfying $1+\alpha>2s$. By the bound $C\min(1,|h|^{1+\alpha})$ on symmetric second differences, \eqref{kernel} holds pointwise by smooth approximation. If $\psi$ is a second profile of speed $d\ge c$, the residual of $\psi(x-ct+b)$ is $(d-c)\psi'\le0$. The corresponding mild inequality follows by mollifying this inequality, as at the start of the proof. Comparison with $\phi$ starts for large $b$, and the infimum of the shifts ordered for all larger shifts is finite by the end limits. At this infimum the same tail argument forces contact. Strict positivity in \eqref{damped} then forces equality of the profiles after translation, whence $d=c$.

For any nonincreasing profile with end values $l_-,l_+$ in $[0,1]$, \eqref{waveLip} and the regularity argument still apply, since $\|\rho_h\|_1=l_{-}-l_{+}\le1$. Integration against $\phi'$ gives
\begin{equation}\label{balance}
 c\int_{\R}|\phi'|^2\,dz=F(l_-)-F(l_+).
\end{equation}
Indeed, integration by parts and translation give
\[
 \int_{\R}\phi'(z)\big(2\phi(z)-\phi(z+h)-\phi(z-h)\big)\,dz=0
 \quad\text{for }h>0 .
\]
The integral of the absolute value is at most $C\min(1,h^{1+\alpha})\|\phi'\|_1$. Since $1+\alpha>2s$, we may integrate in $h$ over $(0,\infty)$ with weight $h^{-1-2s}$.

For the end states $1,0$, use the differentiated formula with damping $\kappa$ starting at time $-T$ and let $T\to\infty$. Since $(f'(\phi)+\kappa)\rho\le0$ off some $[-J,J]$, we obtain
\[
 0<\rho(z)\le C\int_0^\infty e^{-\kappa t}
      (P_t^0\ind_{[-J,J]})(z+ct)\,dt\quad\text{for }z\in\R .
\]
For the line kernel we have
\[
 |k_t(x)|+|x|\,|k_t'(x)|\le Ct|x|^{-1-2s}
       \quad\text{for }x\ne0,\ t>0 .
\]
Indeed the corresponding Gaussian expression at ordinary time $r$ is at most $C|x|^{-1}\min(1,r/|x|^2)$. Average as in Lemma~\ref{remotelemma}. For $|z|>4J$ split the time integral at $|z|/(2+2|c|)$. In the first part the kernel arguments have magnitude at least $|z|/4$, and in the second part the exponential factor suffices. This proves the bound on $\rho$ and hence the tail estimates in \eqref{wavebounds}.

For $2s>1$ we differentiate the identity for $\rho$ over one unit of time. In terms of convolution on the line this gives
\[
 \rho'(z)=(k'_1*\rho)(z+c)
  +\int_0^1\big(k'_t*(f'(\phi)\rho)\big)(z+ct)\,dt
  \quad\text{for }z\in\R .
\]
For $|z|\ge4|c|+1$ split the convolutions at $|y|=|z|/4$. On $|y|\ge |z|/4$, the bound on $\rho(y)$ gives a contribution at most
$C|z|^{-1-2s}(1+\int_0^1 t^{-1/(2s)}\,dt)$. On $|y|<|z|/4$, we have $|z+ct-y|\ge |z|/2$. By the bound on $k'_t$ and $\|\rho\|_1=1$, this part is at most $C|z|^{-2-2s}$. This proves the assertion for $\phi''$.
\end{proof}

\begin{lemma}\label{waveexist}
Under \eqref{bist} and \eqref{simple} there is a wave \eqref{wave} with positive speed.
\end{lemma}
\begin{proof}
Choose polynomials $f_j\to f$ in $C^1([0,1])$ with the same three zeros, signs and positive integral. One may first add $j^{-1}r(1-r)(r-\theta)$ to make the interior zero simple. Approximate the result in $C^1$ by polynomials and subtract the quadratic interpolating the errors at the zeros. Sufficiently close approximation preserves the signs by simplicity.

Use these polynomials on $\R$ when applying the smooth wave theorem. In the variables of \cite[Theorem 1.1]{GZ} the profile is $1-2\phi_j$, the reaction is $-2f_j((1-r)/2)$ and the potential is $4\int_{(1-r)/2}^1 f_j(b)\,db$. The potential increases from zero to its maximum at $1-2\theta$ and decreases to a positive value at $1$. Its derivative is positive at interior points where the potential is at most its value at $1$. The cited theorem therefore gives waves for the smooth reactions. Normalise them by $\phi_j(0)=a$ for a fixed $0<a<\theta$.

By \eqref{waveLip}, the derivatives $\phi_j'$ are bounded independently of $c_j,j$ and have a common H\"older modulus by the proof of Lemma~\ref{linewave}. In view of \eqref{balance}, $\|\phi_j'\|_1=1$ and $\int_0^1f(r)\,dr>0$, the speeds are bounded away from zero. Let $b_j'=f_j(b_j)$ and $b_j(0)=a$. If $b'=f(b)$, $b(0)=a$, then $a-b_j(1)\to a-b(1)>0$ by continuous dependence and the sign of $f$ on $(0,\theta)$. Let $L_*=\sup_j\|f_j'\|_{L^\infty([0,1])}<\infty$. Both solutions take values in $[0,1]$, so we can use the common damping $1+L_*$. Use $(\phi_j-a)_+\le\ind_{(-\infty,0)}$ in the damped formula for the wave and $b_j$. Iterating the positive difference and evaluating at time one and position $c_j$ gives
\[
 a\le b_j(1)+e^{L_*}(P_1^0\ind_{(-\infty,0)})(c_j)\quad\text{for every }j .
\]
Hence $c_j$ is bounded above. Pass to a subsequence in $C^1_{\rm loc}$, with $c_j\to c>0$, and pass to the limit in the mild formula by bounded convergence. The limit is nonincreasing, and its end values are zeros of $f$ by translation in the mild formula. The right value is zero since $a<\theta$. A left value $\theta$ would contradict \eqref{balance}, because $F(\theta)<0$. Thus the left value is one, and positivity of the kernel gives strict inequalities. Lemma~\ref{linewave} gives strict decrease, and a final translation sets $\phi(0)=\theta$.
\end{proof}

The strict inequality for the potential in the exterior problem follows from the wave. For $\rho=-\phi'$ as in Lemma~\ref{linewave}, we have
\begin{equation}\label{potid}
 F(1)-F(\phi(z))=c\int_{-\infty}^z\rho(r)^2\,dr+
 \frac{C_{1,s}}{2s}\int_{z}^{\infty}\int_{-\infty}^{z}
      \frac{\rho(r)\rho(t)}{(t-r)^{2s}}\,dr\,dt
 \quad\text{for }z\in\R .
\end{equation}
Indeed, for $z\in\R$ and $l>0$,
\[
 \int_{-\infty}^z\phi'(r)
   \big(2\phi(r)-\phi(r+l)-\phi(r-l)\big)\,dr
 =-\int_{z}^{z+l}\int_{t-l}^{z}
       \rho(r)\rho(t)\,dr\,dt .
\]
Writing the differences as integrals of $\rho$, we see that the contributions from pairs with both coordinates at most $z$ cancel. The remaining pairs $(r,t)$ lie in $(-\infty,z]\times(z,\infty)$ and satisfy $t-r<l$. Equivalently, $z<t<z+l$ and $t-l<r\le z$. For $\max(0,2s-1)<\alpha<\min(1,2s)$, the absolute integral on the left is at most $C\min(l^{1+\alpha},1)\|\rho\|_1$ by Lemma~\ref{linewave}. Multiply by $C_{1,s}l^{-1-2s}$ and integrate over $0<l<\infty$. For fixed $r\le z<t$, the range of $l$ on the right is $(t-r,\infty)$. Formula \eqref{kernel} and the wave equation give \eqref{potid}. Together with \eqref{balance}, this proves \eqref{potential} for the prescribed wave.

\subsection*{Comparison for one-sided obstacles}
In Lemmas~\ref{cut} and \ref{barriers} let $1/2<s<1$ and allow the one-sided obstacle in Theorem~\ref{entire}.
Take a smooth nonincreasing $\chi$ equal to one on $(-\infty,-1/2]$ and to zero on $[-1/4,\infty)$. For $R\ge16$ and $|b|\le1$ set $\chi_R(x)=\chi(x_1/R)$ and $\psi(z)=\phi(z+R-b)$ for $x\in\R^N$, $z\in\R$. A product of $\chi_R$ and a function of $z$ is evaluated at $z=x_1$. The cutoff puts the support of $\chi_R\psi$ at distance at least $R/4$ from $K$.

\begin{lemma}\label{cut}
There is a constant $C$ independent of $K$ such that
\[
 \|A(\chi_R\psi)-\chi_R D_s\psi\|_\infty\le CR^{-2s}
 \quad\text{for }R\ge16,\ |b|\le1 .
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{linewave}, $\chi_R\psi$ has bounded derivatives through order two and vanishes in a neighbourhood of the obstacle. Hence heat comparison gives the $O(r)$ bound required in \eqref{gen}. For $-R/2\le z\le-R/4$ and ordinary heat time $r>0$, write $(T_r^0\psi)'$ as the convolution of the line Gaussian with $\psi'$. On $|z-l|\le R/8$, \eqref{wavebounds} gives $|\psi'(l)|\le CR^{-1-2s}$. On the complement the Gaussian at $z-l$ is at most $C/R$, uniformly in $r$, and $\|\psi'\|_1=1$. Hence $|(T_r^0\psi)'|\le C/R$ on this strip. It follows that
\[
 (\partial_r-\Delta)(\chi_R T_r^0\psi)
 =-(\partial_{11}\chi_R)T_r^0\psi-2(\partial_1\chi_R)(T_r^0\psi)'
\]
has norm at most $CR^{-2}$. The product vanishes near $\partial\Omega$, so ordinary heat comparison gives
$\|T_r(\chi_R\psi)-\chi_R T_r^0\psi\|_\infty\le C\min(1,r/R^2)$. Integration in \eqref{gen} proves the estimate.
\end{proof}

For $M_0,B_0,T_*>0$ and $\sigma\in\{-1,1\}$ set
\begin{equation}\label{wbar}
 \begin{gathered}
 R(t)=-ct,\qquad e(t)=M_0 R(t)^{-2s},\qquad
 b(t)=B_0\int_{-\infty}^t e(r)\,dr,\\
 w_\sigma(t,x)=\chi_{R(t)}(x)\phi(x_1-ct-\sigma b(t))+\sigma e(t)
 \quad\text{for }t\le-T_*,\ x\in\Om .
 \end{gathered}
\end{equation}

\begin{lemma}\label{barriers}
There are constants $M_0,B_0,T_*>0$, depending only on $N,s,f$, the prescribed wave and $\chi$, for which $w_{-1}$ and $w_1$ in \eqref{wbar} are a subsolution and a supersolution, respectively, on $t\le-T_*$.
\end{lemma}
\begin{proof}
Since $2s>1$, $b(t)=B_0M_0R(t)^{1-2s}/(c(2s-1))$. For fixed $M_0,B_0$ we can therefore arrange $R\ge16$, $b\le1$ and $e\le\delta$. Put $z=x_1-ct-\sigma b(t)$ and $p=\chi_R\phi(z)$. Where $\chi_R$ varies, $z\ge R/2-1$ and $|\partial_t\chi_R|\le C/R$. Thus the errors $\phi(z)\partial_t\chi_R$ and $\chi_R f(\phi(z))-f(p)$ are $O(R^{-2s})$ by \eqref{wavebounds}. From Lemma~\ref{cut} and \eqref{wave} we obtain
\[
 \sigma(\partial_t w_\sigma+Aw_\sigma-f(w_\sigma))
 \ge B_0e\chi_R|\phi'(z)|+e'-CR^{-2s}-e f'(\zeta)\quad\text{for }t\le-T_*,\ x\in\Om ,
\]
with $\zeta$ between $p$ and $w_\sigma$ and $C$ independent of $M_0,B_0$. For $p\le\delta$ or $p\ge1-\delta$, \eqref{ends} and $e'>0$ give the desired sign if $M_0>C/\kappa$. In the remaining interval $\chi_R=1$ for large $R$. The minimum of $-\phi'$ on $\{\delta\le\phi\le1-\delta\}$ is positive. Choose $B_0$ so that its product with this minimum exceeds $L+C/M_0$, and finally take $T_*$ large enough for the preceding bounds.
\end{proof}

\subsection*{Time regularity}
\begin{lemma}\label{time}
At positive elapsed times every solution is continuously differentiable in time in the supremum norm. Its derivative satisfies the mild equation with reaction $f'(u)\partial_t u$.
\end{lemma}
\begin{proof}
By \eqref{sub} the Fourier transform of the law of $S_t$ is $e^{-t(i\xi)^s}$, with the principal branch, by passage to the boundary of the right half-plane. For $j=0,1$ put $m_j(t,\xi)=\partial_t^j e^{-t(i\xi)^s}$. Uniformly for $t$ in compact subintervals of $(0,\infty)$, $m_j$ and its first two $\xi$ derivatives decay exponentially in $|\xi|^s$ for $|\xi|\ge1$, and
\[
 |\partial_\xi^k m_j(t,\xi)|\le C|\xi|^{s-k}
 \quad\text{for }0<|\xi|\le1,\quad k=1,2 .
\]
Their inverse transforms are bounded by $C(1+|r|)^{-1-s}$. Indeed for $|r|\ge1$ integrate once by parts, using continuity at zero. The integral of $|\partial_\xi m_j|$ over $|\xi|\le |r|^{-1}$ is $O(|r|^{-s})$. On the complement a second integration by parts bounds the remaining oscillatory integral of $\partial_\xi m_j$ by
\[
 C|r|^{-1}\left(|r|^{1-s}
       +\int_{1/|r|}^1 a^{s-2}\,da+1\right)\le C|r|^{-s}.
\]
The first integration contributes the other factor $|r|^{-1}$. Fourier inversion and dominated convergence now give continuous differentiability of the density in $L^1$. The identity in law $S_t=t^{1/s}S_1$ shows, by scaling the time difference quotients at fixed $t$, that the derivative has $L^1$ norm $C_s/t$. Thus $\|P_t'\|_{\infty\to\infty}\le C_s/t$. We use a preceding time interval of length one below. On a compact interval of positive elapsed times we can instead use any shorter fixed length below the minimum elapsed time.

Using the same initial time $t-1$ in \eqref{mild} at $t$ and $t+h$, and integrating $\|P_{r+h}-P_r\|\le C\min(1,h/r)$, we find
\[
 \|u(t+h,\cdot)-u(t,\cdot)\|_\infty\le Ch(1+|\log h|)
 \quad\text{for }0<h<1/2 .
\]
For fixed $a<t$, put $g_r=f(u(r,\cdot))$. Subtracting and adding $g_t$ in the time integral gives the right derivative
\[
 P'_{t-a}u(a,\cdot)+P_{t-a}g_t+
 \int_a^t P'_{t-r}(g_r-g_t)\,dr .
\]
Indeed, in taking the difference quotient we keep the subtracted value $g_t$ fixed. The integral of the constant input differentiates at the upper endpoint after a change of variables. The new interval $[t,t+h]$ contributes $o(h)$ for $g_r-g_t$, and the other difference quotients are bounded near $r=t$ by $C(1+|\log(t-r)|)$. This integrable bound also proves continuity of the right derivative, hence continuous differentiability. Taking difference quotients in \eqref{mild} with both endpoints shifted proves the linearised equation.
\end{proof}

\subsection*{The heat flow outside a compact obstacle}
For compact $K$ the reflection term decays faster at infinity. Put $\omega=N-1+2s$.

\begin{lemma}\label{extdefect}
Let $0<s<1$ and let $\Omega$ be the connected exterior of a smooth compact obstacle. There are $D_0,C>0$ depending only on $K,N,s$ such that every bounded measurable function $h$ on $\R^N$ satisfies
\begin{equation}\label{extheat}
 \big|T_r(h|_\Omega)(x)-T_r^0 h(x)\big|
 \le C\|h\|_\infty |x|^{1-N}\min\{1,r/|x|^2\}
 \quad\text{for }r>0,\ |x|\ge D_0 .
\end{equation}
Consequently,
\begin{equation}\label{extsub}
 \big|P_t(h|_\Omega)(x)-P_t^0 h(x)\big|
 \le C\|h\|_\infty t|x|^{-\omega}
 \quad\text{for }t>0,\ |x|\ge D_0 .
\end{equation}
Where the two integrals in \eqref{gen} defining $A(h|_\Omega)$ and $A_0h$ converge, their difference has absolute value at most $C\|h\|_\infty |x|^{-\omega}$ for $|x|\ge D_0$.
\end{lemma}
\begin{proof}
We may take $K$ nonempty. We first show that the Neumann heat kernel $p_r(x,y)$ satisfies
\begin{equation}\label{extp}
 p_r(x,y)\le C_k r^{-N/2}\min\{1,(r/D^2)^k\}
 \quad\text{for } D=|x|\ge D_0,\ y\in\partial\Omega,\ r>0 ,
\end{equation}
for each positive integer $k$. Choose $R$ with $K\subset B_R$. The bounded smooth domain $O=\Omega\cap B_{2R}$ is connected, since each point can be joined in $O$ to the annulus $B_{2R}\setminus\overline B_R$. Extend $b\in H^1(\Omega)\cap L^1(\Omega)$ across $K$ by applying the extension theorem on $O$ \cite{AF} to $b$ minus its average on $O$, and adding the average back. The extension operator on $O$ can be taken bounded both on $L^1$ and on $H^1$. Writing $\widetilde b$ for this extension, we obtain by Poincar\'e's inequality
\[
 \|\widetilde b\|_{L^1(\R^N)}\le C\|b\|_{L^1(\Omega)},\qquad
 \|\nabla\widetilde b\|_{L^2(\R^N)}\le C\|\nabla b\|_{L^2(\Omega)} .
\]
Splitting the Fourier integral for $\|\widetilde b\|_2^2$ at frequency $a>0$ gives the bound $C(a^N\|b\|_1^2+a^{-2}\|\nabla b\|_2^2)$. Optimising in $a$ yields $\|b\|_2^{2+4/N}\le C\|\nabla b\|_2^2\|b\|_1^{4/N}$. Apply this to $T_r b$. Since $(d/dr)\|T_r b\|_2^2=-2\|\nabla T_r b\|_2^2$ and $\|T_r b\|_1\le\|b\|_1$, integration gives $\|T_r\|_{1\to2}\le Cr^{-N/4}$. By symmetry and composition we obtain $p_r\le Cr^{-N/2}$, including boundary points by continuity.

Take $D_0>8R$ and let $\chi_D$ be a smooth radial cutoff taking values in $[0,1]$, zero on $B_{D/4}$ and one outside $B_{D/2}$, obtained by scaling a fixed function. All positive powers of $\Delta$ applied to $\chi_D$ vanish near $\partial\Omega$. Iterating the heat equation for $\chi_D-1$ and using conservation gives
\[
 T_q\chi_D(y)\le q^k\|\Delta^k\chi_D\|_\infty/k!
 \le C_k(q/D^2)^k
 \quad\text{for }q>0,\ y\in\partial\Omega .
\]
For $0<r\le D^2$ and $y\in\partial\Omega$, the interior parabolic mean value inequality gives
\[
 p_r(x,y)\le Cr^{-1-N/2}
 \int_{15r/16}^{r}\int_{B_{\sqrt r/4}(x)}p_q(\xi,y)\,d\xi\,dq .
\]
Since $\chi_D=1$ on $B_{\sqrt r/4}(x)$, symmetry bounds the inner integral by $T_q\chi_D(y)$. The preceding estimate now gives \eqref{extp}.

Put $w(q,y)=T_q^0h(y)$. Green's formula expresses the difference of the two heat evolutions as a boundary integral over $(q,y)\in(0,r)\times\partial\Omega$,
\begin{equation}\label{extflux}
 w(r,x)-T_r(h|_\Omega)(x)
 =\int_{0}^{r}\int_{\partial\Omega}
    p_{r-q}(x,y)\,\partial_\nu w(q,y)\,dS_y\,dq
 \quad\text{for }r>0,\ |x|\ge D_0 .
\end{equation}
Indeed, differentiate $T_{r-q}(\zeta_J w(q,\cdot))(x)$ in $q$, with a smooth cutoff $\zeta_J$ equal to one on $B_J$ and zero outside $B_{2J}$, for $J>\max(D_0,2|x|)$. Green's formula gives the stated boundary term and an interior term with input $-2\nabla\zeta_J\cdot\nabla w-w\Delta\zeta_J$. Its integral is at most $C\|h\|_\infty(J^{-1}\sqrt r+J^{-2}r)$ in absolute value, by the Gaussian gradient estimate. Integrate first away from the endpoints and let the endpoints tend to zero and $r$. At zero use the local $L^1$ initial trace, and at $r$ the heat initial trace for the smooth product. The boundary integral converges by \eqref{extp} and $\|\nabla w(q,\cdot)\|_\infty\le Cq^{-1/2}\|h\|_\infty$. Letting $J\to\infty$ gives \eqref{extflux}.

Taking $k>(N+1)/2$ in \eqref{extp}, and setting $\theta_1=(r-q)/D^2$ and $\theta_2=r/D^2$, we bound the right side of \eqref{extflux} by
\[
 C\|h\|_\infty D^{1-N}
 \int_0^{\theta_2}(\theta_2-\theta_1)^{-1/2}\theta_1^{-N/2}
       \min(1,\theta_1^k)\,d\theta_1 .
\]
For $\theta_2\le1$ the integral is bounded by $C\theta_2^{k+(1-N)/2}\le C\theta_2$. For $\theta_2\ge1$ it is bounded by $\int_0^{\theta_2}(\theta_2-\theta_1)^{-1/2}\theta_1^{-1/2}\,d\theta_1=\pi$, since $N\ge2$. This proves \eqref{extheat}. By \eqref{sub} one has $\E\min(1,S_t/D^2)\le C(1-e^{-tD^{-2s}})\le CtD^{-2s}$. Averaging \eqref{extheat} gives \eqref{extsub}, and integrating against $r^{-1-s}\,dr$ gives the assertion for \eqref{gen}.
\end{proof}

\begin{lemma}\label{lowincoming}
Let $K$ be compact and $0<s<1$. Under \eqref{bist} and \eqref{wave} there is an entire solution satisfying \eqref{incoming}, with
\begin{equation}\label{compactpast}
 \sup_{x\in\Om}|u(t,x)-\phi(x_1-ct)|\le C_K|t|^{-2s}
 \quad\text{for all sufficiently negative }t .
\end{equation}
\end{lemma}
\begin{proof}
Write $\rho=-\phi'$ and $\omega=N-1+2s>1$. The integrability of $|t|^{-\omega}$ near $-\infty$ will allow us to compare with translates of the wave whose shifts tend to zero.

Take $\max(0,2s-1)<\alpha<\min(1,2s)$, so $\phi\in C_b^{1,\alpha}(\R)$ by Lemma~\ref{linewave}. We first justify \eqref{gen} for restrictions of functions $q\in C_b^{1,\alpha}(\R^N)$ constant on a neighbourhood of $K$. By convolution with a smooth even mollifier of radius $\sqrt r$, obtain $q_r$ such that
\[
 \|q-q_r\|_\infty+r\|\Delta q_r\|_\infty\le Cr^{(1+\alpha)/2}
 \quad\text{for all sufficiently small }r>0 .
\]
The estimate follows by subtracting the affine Taylor polynomial inside both convolutions. Since $q_r$ is still constant near $K$, ordinary heat comparison gives
$\|T_rq-q\|_\infty\le Cr^{(1+\alpha)/2}$. The same estimate holds uniformly for all sufficiently fine mollifications of $q$. As $(1+\alpha)/2>s$, dominated convergence in \eqref{gen} and closedness of the generator on the subspace of strong continuity prove the formula for $q$. In free space the argument applies to every $q\in C_b^{1,\alpha}(\R^N)$. For the functions used below, time dependence is continuously differentiable in the supremum norm and the $C^{1,\alpha}$ bounds are uniform on compact time intervals. The generator values are norm continuous there by the same domination. We can therefore integrate the differential inequalities to obtain \eqref{damped}.

Choose $R_0>1$ with $K\subset B_{R_0}$ and a smooth function $\xi$ on $\R^N$, taking values in $[0,1]$, zero on $B_{R_0}$ and one off $B_{2R_0}$. Let $H_0$ be a positive smooth radial function bounded by one, equal to one on $B_1$ and to $|x|^{-\omega}$ outside $B_2$. For $R>4R_0$ put $h_R(x)=H_0(x/R)$. We have
\begin{equation}\label{slowweight}
 |Ah_R|\le C_K(R^{-2s}+R^{-\omega})h_R\quad\text{on }\Om
\end{equation}
for large $R$. In fact $\|\Delta h_R\|_\infty\le CR^{-2}$, so \eqref{gen} and the heat estimate by $C\min(1,r/R^2)$ give the bound on $B_R$. Outside $B_R$, Lemma~\ref{extdefect} bounds the difference from the free operator by $C_K|x|^{-\omega}\le C_KR^{-\omega}h_R(x)$. By scaling, it remains to verify $|A_0H_0|\le CH_0$. For $d=|x|\ge4$, the second difference in \eqref{kernel} on $|z|<d/2$ contributes at most $Cd^{-\omega-2s}$. The remaining terms are bounded by
\[
 Cd^{-\omega-2s}+Cd^{-N-2s}\int_{B_{2d}}H_0(y)\,dy
 \le Cd^{-\omega}.
\]
Indeed the last integral is bounded by $Cd^{N-\omega}$ if $\omega<N$, by $C(1+\log d)$ if $\omega=N$, and by $C$ if $\omega>N$. We used $\omega<N+2s$. On $B_4$ the claim follows from smoothness and positivity. This proves \eqref{slowweight}.

For $|a|\le1$ put $\Phi_a(t,x)=\phi(x_1-ct-a)$ and
\[
 D_a=A(\xi\Phi_a)-\xi A_0\Phi_a+\xi f(\Phi_a)-f(\xi\Phi_a)\quad\text{for }t\in\R,\ x\in\Om .
\]
By Lemma~\ref{extdefect} applied to $\xi\Phi_a$ and \eqref{kernel} applied to $(1-\xi)\Phi_a$, there is $R_1\ge4R_0$ such that
\begin{equation}\label{slowdefect}
 |D_a(t,x)|\le C_K|x|^{-\omega}
 \quad\text{for }|x|\ge R_1,\ t\in\R,\ |a|\le1 .
\end{equation}
Indeed $|A_0((1-\xi)\Phi_a)(t,x)|$ is bounded by $C_K|x|^{-N-2s}$ since $1-\xi$ has bounded support. For the estimate near $K$, we claim that
\begin{equation}\label{compactnear}
 \|D_a(t,\cdot)\|_\infty\le C_K|t|^{-2s}
 \quad\text{for } |a|\le1 \text{ and all sufficiently negative }t .
\end{equation}
Put $J=c|t|$ and take a smooth cutoff $\zeta_J$ equal to one on $B_{J/3}$, zero outside $B_{J/2}$, with derivatives of orders $i=1,2$ bounded by $CJ^{-i}$. For $q=\xi\Phi_a$ or $q=\Phi_a$, we have $\|\zeta_J q\|_\infty\le CJ^{-2s}$ by \eqref{wavebounds}. If $s>1/2$ the same estimate holds for its first two derivatives. For $s\le1/2$ put $\beta=\alpha/(1+2s)$. Then
\[
 \|\zeta_J q\|_{C^{1,\beta}(\R^N)}\le C_K J^{-2s}\quad\text{for }|a|\le1\text{ and all sufficiently large }J .
\]
Indeed $\zeta_J\nabla\Phi_a$ has norm $O(J^{-1-2s})$ in $L^\infty$ and bounded $C^\alpha$ norm. Interpolation bounds its $\beta$-H\"older seminorm by $CJ^{-(1+2s)(1-\beta/\alpha)}=CJ^{-2s}$. The terms with a derivative on either cutoff have $C^1$ norm at most $C_K J^{-2s}$.

Apply $A$ to the first choice of $q$ and $A_0$ to the second. By \eqref{gen} and the mollification estimate above for $\beta$ when $s\le1/2$, the operator applied to $\zeta_J q$ has supremum norm at most $C_K J^{-2s}$ in both cases. For $s>1/2$ use the second derivative bound directly. On $B_{J/4}$ the contribution of $(1-\zeta_J)q$ is also $O(J^{-2s})$. Indeed its absolute value is bounded by a smooth radial cutoff vanishing on $B_{J/4}$, equal to one outside $B_{J/3}$ and with Laplacian bounded by $CJ^{-2}$. The heat evolution of this cutoff on $B_{J/4}$ is bounded by $C\min(1,r/J^2)$ at ordinary time $r$, by comparison. Integration in \eqref{gen} proves the estimate. The reaction terms in $D_a$ are $O(J^{-2s})$ on $B_{J/4}$ by the Lipschitz bound and \eqref{wavebounds}. Outside this ball, \eqref{slowdefect} suffices since $\omega>2s$. This proves \eqref{compactnear}.

Choose $0<\varepsilon<\delta$ and take $R=(A_*/\varepsilon)^{1/\omega}$ for a sufficiently large constant $A_*$ independent of $\varepsilon$. With $h=\varepsilon h_R$, \eqref{slowweight} gives $|Ah|\le\kappa h$ everywhere, and \eqref{slowdefect} gives $|D_a|\le\kappa h$ on $|x|\ge R$ since $h_R(x)\ge c_0R^\omega|x|^{-\omega}$ there for some $c_0>0$. By \eqref{compactnear}, $|D_a|\le\kappa h$ also on $B_R$ for $t\le-T_\varepsilon$, where $T_\varepsilon=C_*\varepsilon^{-1/(2s)}$ for a sufficiently large $C_*$ independent of $\varepsilon$. With $B>0$ to be chosen let
\[
 b(t)=\frac{B\varepsilon R^\omega}{\omega-1}|t|^{1-\omega},
 \qquad w_\sigma(t,x)=\xi(x)\Phi_{\sigma b(t)}(t,x)+\sigma h(x)
 \quad\text{for }t<0,\ x\in\Om,\ \sigma\in\{-1,1\}.
\]
For $b(t)\le1$ and $t$ sufficiently negative, put $z=x_1-ct-\sigma b(t)$ and $p=\xi(x)\phi(z)$. By \eqref{wave},
\[
 \sigma(\partial_t w_\sigma+Aw_\sigma-f(w_\sigma))
 \ge b'(t)\xi(x)\rho(z)-2\kappa h-f'(\zeta)h\quad\text{for }t\le-T_\varepsilon,\ x\in\Om ,
\]
where $\zeta$ lies between $p$ and $w_\sigma$. This is nonnegative when $p\le\delta$ or $p\ge1-\delta$ by \eqref{ends}. Otherwise $\xi=1$, $|z|$ is bounded and $|x|\ge c|t|/2\ge2R$ for sufficiently negative $t$. Hence $h\le C\varepsilon R^\omega |t|^{-\omega}$ there. Since $\rho$ has a positive minimum on $\{\delta\le\phi\le1-\delta\}$, we may fix $B$ large enough to give the same sign. Here $b(t)=BA_*|t|^{1-\omega}/(\omega-1)$ is independent of $\varepsilon$. Since $\omega>2s$, the choice of $T_\varepsilon$ gives $c T_\varepsilon\ge4R$ after increasing $C_*$. Enlarging $C_*$ further ensures all these estimates, $b(t)\le1$ and $\Phi_0(t,\cdot)\le\varepsilon$ on $B_{2R_0}$ whenever $t\le-T_\varepsilon$, by \eqref{wavebounds}.

For each integer $n>0$ solve from $u_n(-n,x)=\Phi_0(-n,x)$. When $n\ge T_\varepsilon$, the initial values lie between the two comparison functions by monotonicity of $\phi$ and the last bound on $B_{2R_0}$. Thus
\[
 w_{-1}(t,\cdot)\le u_n(t,\cdot)\le w_1(t,\cdot)
 \quad\text{for }-n\le t\le-T_\varepsilon .
\]
On each compact time interval the solutions are equicontinuous in time for all sufficiently large $n$, by the time modulus in Lemma~\ref{time} using one unit of past evolution. For $0<\tau<1$ their distance in supremum norm from $P_\tau u_n(t-\tau,\cdot)$ is at most $\tau\|f\|_{L^\infty([0,1])}$. For fixed $\tau$ the latter functions are equicontinuous up to the boundary on compact sets, by the ordinary heat gradient estimate and $\E S_\tau^{-1/2}<\infty$. Letting $\tau\downarrow0$ gives spatial equicontinuity.

A diagonal subsequence converges locally uniformly on $\R\times\Om$, and bounded convergence in \eqref{mild} gives an entire solution $u$. The initial profiles used for this sequence are independent of $\varepsilon$. For each such $\varepsilon$ the comparison therefore passes to $u$ for all $t\le-T_\varepsilon$. By the bounds on $h$ and $\Phi_0$ we have
\[
 \|u(t,\cdot)-\Phi_0(t,\cdot)\|_\infty
 \le 2\varepsilon +\|\phi'\|_\infty b(t)
 \quad\text{for }t\le-T_\varepsilon .
\]
For each sufficiently negative $t$, take $\varepsilon=(C_*/|t|)^{2s}$. Since $\omega-1\ge2s$, this proves \eqref{compactpast}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{entire} and the assertion following \eqref{v}]
For compact $K$ we have existence and \eqref{compactpast} by Lemma~\ref{lowincoming}. To obtain the estimate uniform in $K$ and cover one-sided obstacles, take $1/2<s<1$. For integers $n>T_*$ solve from $u_n(-n,\cdot)=(w_{-1}(-n,\cdot))_+$. Lemma~\ref{barriers} gives
\[
 \max(0,w_{-1})\le u_n\le\min(1,w_1)
 \quad\text{for }-n\le t\le-T_* .
\]
In particular $u_{n+1}(-n,\cdot)\ge u_n(-n,\cdot)$. Comparison orders the solutions for all later times. Their increasing limit satisfies \eqref{mild} by bounded convergence against the Markov kernels. By \eqref{wbar} and \eqref{wavebounds} the error in \eqref{incoming} is at most $\|\phi'\|_\infty b(t)+e(t)+CR(t)^{-2s}$, giving \eqref{past}. The uniqueness argument below identifies the two constructions when both apply.

For all the cases in the theorem, positivity of the kernel in \eqref{damped} and comparison with the constants give $0<u<1$, since the incoming condition gives intermediate values at arbitrarily early times.

Let $u,\tilde u$ satisfy \eqref{incoming}, and fix $h>0$. Choose $D_h$ so large that $\phi(z)$ and $\phi(z-ch)$ lie within $\delta/2$ of the same endpoint whenever $|z|\ge D_h$. On $[-D_h,D_h]$ the difference $\phi(z-ch)-\phi(z)$ has a strictly positive minimum. Consequently, for all sufficiently negative $t$,
\[
 u(t,x)<\tilde u(t+h,x)\quad\text{if }|x_1-ct|\le D_h .
\]
Off the strip both values lie in a common interval of \eqref{ends}. Applying \eqref{decayorder} from time $a$ and letting $a\to-\infty$ gives $u(t,x)\le\tilde u(t+h,x)$, first in the past and then everywhere by comparison. Letting $h\downarrow0$ and reversing the roles gives uniqueness. With $\tilde u=u$, Lemma~\ref{time} gives $\partial_tu\ge0$. The strict inequality on the strip and the mean value theorem give arbitrarily early times $r$ at which $\partial_tu(r,\cdot)$ is positive somewhere. The linearised version of \eqref{damped} gives $\partial_tu(t,\cdot)\ge e^{-L(t-r)}P_{t-r}\partial_tu(r,\cdot)>0$ for $t>r$.

Bounded convergence in \eqref{mild} shows that $v$ is stationary and thus continuous by heat regularisation. Dini's theorem gives local uniform convergence. From $v\ge u(a,\cdot)$ and \eqref{incoming} we get \eqref{left}, first taking $a$ sufficiently negative, then $x_1$ sufficiently negative. If $w$ is stationary and satisfies \eqref{left}, choose $D_0$ so that $w\ge1-\delta$ on $x_1<-D_0$. For sufficiently negative times $u\le\delta$ on $x_1\ge-D_0$ by \eqref{incoming}. Wherever $u>w$, both values thus lie in a common interval of \eqref{ends}. Applying \eqref{decayorder} from $a\to-\infty$ and then comparison gives $u\le w$. Letting $t\to\infty$ proves minimality.
\end{proof}

\subsection*{The error in a half-space and outside large balls}
We prove Theorem~\ref{uniformorder} in two steps. Reflection in $\partial\Pi$ places a second wave on the opposite side of the plane. During a time interval of length $T/2$ the interaction between the two waves produces a displacement of at least a fixed multiple of $d_s(T)$. We then approximate $\Pi$ by exteriors of balls.

\begin{lemma}\label{flatstep}
There are $\varepsilon_0>0$ and $T_0\ge1$ such that, for $T\ge T_0$, every solution $U$ in $\Pi$ on $[-T,-T/2]$ satisfies
\begin{equation}\label{flatmargin}
 \mathcal E_\Pi(U,-T)\le\varepsilon_0 d_s(T)
 \quad\Longrightarrow\quad
 U(-T/2,-cTe_1/2)\ge\phi(0)+3\varepsilon_0 d_s(T).
\end{equation}
\end{lemma}
\begin{proof}
Let $\widetilde U(t,x)=U(t,-|x_1|,x')$. Even reflection gives the free heat evolution from even data. By \eqref{sub} and \eqref{mild}, $\widetilde U$ is therefore a free solution. Put $\mu=d_s(T)$ and assume the inequality on the left of \eqref{flatmargin}. For positive constants $a\le1$, $B$ and $\varepsilon_0\le\delta$ to be fixed, set
\[
 q(t)=\varepsilon_0\mu e^{-\kappa(t+T)},\qquad
 \eta(t)=\frac{a\mu}{T}(t+T)-B\int_{-T}^{t}q(r)\,dr
 \quad\text{for }-T\le t\le-T/2 .
\]
For $\sigma\in\{1,-1\}$ put
\[
 z_\sigma(t,x)=\sigma x_1-ct-\eta(t),\qquad
 W_\sigma(t,x)=\phi(z_\sigma(t,x))-q(t),\qquad
 W=\max\{W_1,W_{-1}\}
\]
for $-T\le t\le-T/2$ and $x\in\R^N$. Since $\phi$ decreases, $W=W_1$ for $x_1\le0$ and $W=W_{-1}$ for $x_1\ge0$. By the initial inequality, $W(-T)\le\widetilde U(-T)$ almost everywhere.

Let $\rho=-\phi'$ and let $A_0$ be the free operator in \eqref{kernel} for $n=N$. By \eqref{wave}, for $z=z_\sigma(t,x)$ we have
\[
 \begin{aligned}
 \partial_tW_\sigma+A_0W_\sigma-f(W_\sigma)
 &=\frac{a\mu}T\rho(z)
   +\big(\kappa+f'(\zeta)-B\rho(z)\big)q(t)
 \le \frac{a\mu}T\rho(z),
 \end{aligned}
\]
where $\zeta$ lies between $\phi(z)-q(t)$ and $\phi(z)$. Indeed, \eqref{ends} gives the sign of the coefficient of $q$ when $\phi(z)\le\delta$ or $\phi(z)\ge1-\delta$. On the intervening compact interval choose $B$ large, using the strict positivity of $\rho$ in \eqref{wavebounds}. We impose $B\varepsilon_0/\kappa\le a/4$, so $|\eta|\le1$.

Fix $x_1\le0$ and set $R=(1+c)T+|x_1|$. Since $R\le C T(1+|z_1(t,x)|)$ and $\mu/T\le T^{-2s}$, it follows from \eqref{wavebounds} that
\begin{equation}\label{flatcost}
 \frac{a\mu}{T}\rho(z_1(t,x))\le C a R^{-2s}
 \quad\text{for }-T\le t\le-T/2 .
\end{equation}
To estimate the contribution from the other half-space, fix a nonzero $\chi\in C_c^\infty((1,2))$ with $0\le\chi\le1/2$. If $R<y_1<2R$, then $z_1(t,y)\ge T-1$ and $z_{-1}(t,y)\le -T+1$. The end limits in \eqref{wave} give $W(t,y)-W_1(t,y)\ge\chi(y_1/R)$ on $\R^N$ for all sufficiently large $T$. By \eqref{kernel}, $\min_{[-1,0]}(-D_s\chi)>0$. Scaling the free semigroup and applying \eqref{gen} on the line, we obtain a constant $b>0$ such that
\begin{equation}\label{flatgain}
 P_h^0(W(t)-W_1(t))(x)
 \ge (P_{hR^{-2s}}^0\chi)(x_1/R)
 \ge b h R^{-2s}\quad\text{for }0<h\le1 ,
\end{equation}
after increasing $T_0$. The constants in \eqref{flatcost} and \eqref{flatgain} are independent of $a,\varepsilon_0$.

Choose $a$ so that $Ca\le b/4$ in \eqref{flatcost}. We verify the subsolution inequality directly for the maximum. By \eqref{wave} and Lemma~\ref{linewave}, each $W_\sigma$ is differentiable in the supremum norm and has continuous generator values. For fixed $T$, the norm expansion of $W_\sigma(t+h)-e^{-Lh}P_h^0W_\sigma(t)$ is uniform in $t$. Indeed the time derivative and the generator are norm continuous on this compact time interval. At points with $x_1\le0$, the same function $W_1$ gives the maximum at $t$ and $t+h$. Hence by \eqref{flatcost} and \eqref{flatgain},
\[
 \begin{aligned}
 W(t+h,x)
 &\le e^{-Lh}P_h^0W(t)(x)+hG(W(t,x))\\
 &\hspace{1cm}+(Ca-be^{-Lh})hR^{-2s}+o_T(h)
 \quad\text{for }-T\le t<t+h\le-T/2 .
 \end{aligned}
\]
Reflection gives the same inequality for $x_1\ge0$. For small $h$ the term containing $R^{-2s}$ is nonpositive. Iterating on equal subdivisions of any subinterval and taking $h\downarrow0$ gives the subsolution inequality in \eqref{damped}. Indeed, $G(W(t))$ is continuous in time with values in the space of bounded uniformly continuous functions, so the sums converge in norm and the total remainder tends to zero. Comparison now gives $\widetilde U\ge W$.

Finally let $m_0=\min_{[-1,0]}\rho>0$ and choose
$\varepsilon_0<\min\{\delta,\kappa a/(4B),a m_0/16\}$. Since $\eta(-T/2)\ge a\mu/4$, evaluation at $x=-cTe_1/2$ gives
\[
 U(-T/2,x)-\phi(0)\ge (a m_0/4-\varepsilon_0)\mu\ge3\varepsilon_0\mu .
\]
This proves \eqref{flatmargin}.
\end{proof}

To pass from reflection to compact obstacles, set $K_R=\overline B_R(Re_1)$ and $\Omega_R=\R^N\setminus K_R$ for $R>0$. The two constructions are shown in Figure~\ref{figreflection}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\begin{scope}
 \fill[region] (-3.12,0) rectangle (0,2.65);
 \draw[-{Stealth[length=1.5mm]},thin] (-3.22,0) to (3.32,0) node[right] {$x_1$};
 \draw[guide] (0,-.06) to (0,2.72);
 \node[solidink,fill=white,inner sep=1.8pt] at (0,2.27) {$\partial\Pi$};
 \draw[sea,thin,dashed] plot[domain=0:3.05,samples=60] (\x,{.23+2.04*exp(-3.25*(\x+1.55))/(1+exp(-3.25*(\x+1.55)))});
 \draw[accent,thin,dashed] plot[domain=-3.05:0,samples=60] (\x,{.23+2.04*exp(-3.25*(-\x+1.55))/(1+exp(-3.25*(-\x+1.55)))});
 \draw[sea,line width=1pt] plot[domain=-3.05:0,samples=70] (\x,{.23+2.04/(1+exp(3.25*(\x+1.55)))});
 \draw[accent,line width=1pt] plot[domain=0:3.05,samples=70] (\x,{.23+2.04/(1+exp(3.25*(-\x+1.55)))});
 \node[sea] at (-2.57,1.56) {$W_1$};
 \node[accent] at (2.52,1.56) {$W_{-1}$};
 \draw[flow] (-1.88,2.53) to (-.93,2.53);
 \draw[-{Stealth[length=1.8mm]},line width=.75pt,accent] (1.88,2.53) to (.93,2.53);
 \node at (0,-.39) {(a) Even reflection};
\end{scope}
\begin{scope}[shift={(7.55,1.34)}]
 \fill[region] (-2.64,-1.34) rectangle (0,1.34);
 \draw[fill=solidink!10,draw=solidink,line width=.65pt] (1.32,0) circle (1.32);
 \draw[fill=solidink!26,draw=solidink,line width=.65pt] (.66,0) circle (.66);
 \draw[guide] (0,-1.35) to (0,1.35);
 \draw[-{Stealth[length=1.5mm]},thin] (-2.75,0) to (3.10,0) node[right] {$x_1$};
 \fill[solidink] (0,0) circle (1.1pt);
 \fill[solidink] (.66,0) circle (1.1pt);
 \fill[solidink] (1.32,0) circle (1.1pt);
 \node[below left,inner sep=2pt] at (0,0) {$0$};
 \node at (.64,.29) {$K_R$};
 \node at (1.83,.65) {$K_{2R}$};
 \node[sea] at (-1.4,.61) {$\Pi$};
 \node at (0,-1.73) {(b) Balls tangent to $\partial\Pi$};
\end{scope}
\end{tikzpicture}
\caption{In (a) the solid curves give the maximum of the two reflected profiles at a fixed negative time. In (b) the part of the exterior to the right of the plane has vanishing volume in each fixed bounded set as $R\to\infty$.}
\label{figreflection}
\end{figure}

In the next lemma the superscripts $R$ and $\Pi$ on the semigroups indicate the domains $\Omega_R$ and $\Pi$.

\begin{lemma}\label{balllimit}
Let $h_R:\Omega_R\to[0,1]$ be measurable and converge pointwise on $\Pi$ to $h$. The solutions of \eqref{mild} with initial values $h_R$ at time zero converge at every $(t,x)\in(0,\infty)\times\Pi$ to the solution on $\Pi$ with initial value $h$.
\end{lemma}
\begin{proof}
We first show $T_r^R h_R(x)\to T_r^\Pi h(x)$ for $r>0$ and $x\in\Pi$. In this step it suffices that the data be uniformly bounded. Write $b_R(r,x)=T_r^R h_R(x)$. Since $\Pi\subset\Omega_R$, interior heat estimates give local uniform convergence of a subsequence on $(0,\infty)\times\Pi$. Denote its limit by $b$. For $\zeta\in C_c^\infty([0,\infty)\times\R^N)$ even in $x_1$, integration by parts gives
\[
 \begin{aligned}
 \int_0^\infty\!\int_{\Omega_R} b_R(-\partial_r\zeta-\Delta\zeta)\,dx\,dr
 &=\int_{\Omega_R}h_R(x)\zeta(0,x)\,dx\\
 &\quad-\int_0^\infty\!\int_{\partial\Omega_R} b_R\partial_\nu\zeta\,dS_x\,dr .
 \end{aligned}
\]
Here $dS_x$ is surface measure. The identity follows first from a positive initial time and then by the local initial trace. On each fixed $B_J$ the boundary satisfies $x_1=|x|^2/(2R)$ and $\nu=e_1-x/R$. Its area in $B_J$ is bounded for $R>2J$, since the cap is a graph with bounded slope. Evenness gives $\partial_1\zeta(r,0,x')=0$, so $|\partial_\nu\zeta|\le C_J/R$ there. Moreover $\Omega_R\setminus\Pi$ in $B_J$ lies in $0\le x_1<J^2/(2R)$. The boundary term tends to zero and bounded convergence gives the identity on $\Pi$ with data $h$.

Reflect $b$ and $h$ evenly in $x_1$. The identity then holds on $\R^N$ for even tests and hence, by symmetry, for all tests. Uniqueness for the bounded Cauchy problem for the heat equation identifies $b$ with $T_r^\Pi h$. In particular every subsequence has the same limit. By \eqref{sub} and bounded convergence, $P_t^R h_R(x)\to P_t^\Pi h(x)$ for $t>0$, $x\in\Pi$. Applying this assertion successively in the Picard iteration of \eqref{mild} gives convergence at each step. On $[0,M]$ the differences of successive iterates starting from zero are bounded by $(LM)^j/j!$ for $j\ge0$, independently of $R$, by contractivity. Summing proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{uniformorder}]
The upper bound follows from \eqref{past} for $s>1/2$ and from $0\le u_K,\phi\le1$ for $s\le1/2$. Lemma~\ref{flatstep} gives \eqref{sharpflat} with $\varepsilon_0$ in place of $c_*$. Fix $T\ge T_0$ and put $\varepsilon=\varepsilon_0 d_s(T)$. On $\Omega_R$ and on $\Pi$ solve from the same initial function $(\phi(x_1+cT)-\varepsilon)_+$ at $-T$. By Lemmas~\ref{flatstep} and \ref{balllimit} the solution on $\Omega_R$ is at least $\phi(0)+2\varepsilon$ at $(-T/2,-cTe_1/2)$ for every sufficiently large $R$, depending on $T$. If $\mathcal E_{\Omega_R}(u_{K_R},-T)\le\varepsilon$, comparison gives the same lower bound for $u_{K_R}$. Therefore
\[
 \max\{\mathcal E_{\Omega_R}(u_{K_R},-T),
          \mathcal E_{\Omega_R}(u_{K_R},-T/2)\}\ge\varepsilon_0 d_s(T)
 \quad\text{for }R\ge R(T).
\]
Apply this estimate with $2T$ in place of $T$. By translation invariance and uniqueness in Theorem~\ref{entire},
\[
 u_{K+b e_1}(t,x)=u_K(t-b/c,x-b e_1)
 \quad\text{for } b\ge0,\ t\in\R,\ x\in\R^N\setminus(K+b e_1) .
\]
Indeed the two arguments of $\phi$ in \eqref{incoming} coincide. If the larger error occurs at $-2T$, take $b=cT$. In the other case take $b=0$. Both choices give a ball in $\mathcal B$ with error at least $\varepsilon_0 d_s(2T)$ at $-T$. This proves \eqref{sharpballs} with $c_*=\varepsilon_0\min\{1,2^{1-2s}\}$.
\end{proof}

\section{The state left behind the front}\label{stat}
The limit in \eqref{left} gives a region where $v$ is close to one. To reach points on the other side of $K$ we compare $v$ with translates of a function supported on a ball. In Lemmas~\ref{ball} and \ref{distcomp} we allow a Lipschitz reaction $f$ on $[0,1]$ satisfying \eqref{potential}. In those lemmas extend $f$ by zero outside $[0,1]$, take $L>\Lip(f)$ and set $G(r)=Lr+f(r)$. Formula \eqref{damped} and the resolvent characterisation still apply.

\begin{lemma}\label{ball}
Let $f$ be Lipschitz on $[0,1]$ and satisfy \eqref{potential}. For each $m\in(0,1)$ there are $R_0>0$, a function $\psi$ supported in $\overline B_{R_0}$, and a point $y_0\in B_{R_0}$ with the following properties. One has $0\le\psi\le\|\psi\|_\infty<1$, and for each $\overline B_{R_0}(z)\subset\Omega$ the function $\psi_z(x)=\psi(x-z)$ is a stationary mild subsolution. If a positive stationary solution $w$ dominates $\psi_z$ at one such centre, then
\[
 w\ge\psi_b,\qquad w(b+y_0)\ge m
\]
for every $b$ in the same connected component of $\{b\in\R^N:\dist(b,K)>R_0\}$. For $K=\varnothing$ the set of centres is $\R^N$.
\end{lemma}
\begin{proof}
The construction works in every dimension, including one, for $0<s<1$. Let $J_R$ be the nonnegative Dirichlet Laplacian in $B_R$. Minimise
\[
 \tfrac12\|J_R^{s/2}h\|_2^2-\int_{B_R}F(h)\,dx
 \quad\text{over }h\in D(J_R^{s/2}).
\]
The first eigenvalue is positive, $F$ is bounded above and the form domain embeds compactly in $L^2(B_R)$ by eigenfunction expansion. Since $f$ is Lipschitz and $f(0)=0$, the potential integral is continuous under strong $L^2$ convergence. Hence a minimiser exists. If $h_* = \min(1,\max(0,h))$, then $F(h_*)\ge F(h)$ and $\|J_R^{s/2}h_*\|_2\le\|J_R^{s/2}h\|_2$. To see the energy inequality, let $p_r^{B_R}(x,y)$ denote the kernel of $e^{-rJ_R}$. By symmetry, for $r>0$,
\[
 \begin{aligned}
 \big(h,(I-e^{-rJ_R})h\big)_{L^2(B_R)}
 &=\frac12\iint\limits_{B_R\times B_R}
        (h(x)-h(y))^2 p_r^{B_R}(x,y)\,dx\,dy\\
 &\quad+\int_{B_R}h(x)^2\big(1-(e^{-rJ_R}\ind_{B_R})(x)\big)\,dx .
 \end{aligned}
\]
Since $e^{-rJ_R}\ind_{B_R}\le1$, each term for $h_*$ is bounded above by the corresponding term for $h$. Integrating against $\frac{s}{\Gamma(1-s)}r^{-1-s}\,dr$ on $(0,\infty)$ gives the energy inequality by spectral calculus, as in \eqref{gen}.

By \eqref{potential} choose a smooth $0\le\zeta\le1$ supported in $B_1$, equal to one on a sufficiently large concentric ball that
\[
 |B_1|^{-1}\int_{B_1}F(\zeta)\,dx>\max_{0\le b\le m}F(b).
\]
The two terms at $\zeta(\cdot/R)$ scale as $R^{N-2s}$ and $R^N$, respectively. Choose $R_0$ so that the minimum is below $-|B_{R_0}|\max_{[0,m]}F$. A truncated minimiser $\psi$ then has $\|\psi\|_\infty>m$. The first variation gives
\[
 \psi=(L+J_{R_0}^s)^{-1}G(\psi)\quad\text{in }B_{R_0}.
\]
The resolvent is an integral of subordinated Dirichlet heat. It gives a continuous representative vanishing on the boundary by bounded convergence. Moreover $G(\psi)\le L$, and the Dirichlet heat evolution of one is strictly below one on the closed ball at any positive time. Thus $\|\psi\|_\infty<1$. Choose $y_0$ with $m<\psi(y_0)$.

Extend $\psi$ by zero. Ordinary heat comparison on the ball gives domination of the killed heat evolution there by $T_r$ on nonnegative inputs, after translation. By \eqref{sub} this carries over to $P_t$. Splitting the Dirichlet resolvent integral at $t$ therefore gives the subsolution inequality in \eqref{damped} on the whole domain. If $w\ge\psi_z$, the resolvent formulas also give
\[
 w-\psi_z\ge\mathcal S(\ind_{\Omega\setminus B_{R_0}(z)}G(w))
 \quad\text{on }\overline B_{R_0}(z).
\]
The right side is continuous and strictly positive there. Its positive minimum and uniform continuity of $w$ on compact sets show that the admissible centres form a relatively open set. Continuity makes this set relatively closed as well. The assertion follows by connectedness.
\end{proof}

\begin{lemma}\label{farone}
One has $0<v\le1$ on $\Om$ and $v(x)\to1$ as $|x|\to\infty$.
\end{lemma}
\begin{proof}
Since $v\ge u(0,\cdot)$, Theorem~\ref{entire} gives $v>0$. Fix any $0<m<1$ and apply Lemma~\ref{ball}, using \eqref{potid} and \eqref{balance}. Choose $R$ with $K\subset B_{R-R_0}$. The set $\{|z|>R\}$ is connected since $N\ge2$. By \eqref{left} and $\|\psi\|_\infty<1$, the function $v$ dominates a translate of $\psi$ centred in this set far to the left. For $|x|>R+R_0$ the centre $x-y_0$ belongs to the same set. Lemma~\ref{ball} therefore yields $v(x)\ge m$ there. Letting $m\uparrow1$ proves the limit.
\end{proof}

\begin{lemma}\label{distcomp}
Let $0<s<1$ and let $f$ be Lipschitz on $[0,1]$ and satisfy \eqref{potential}. Let $d$ be $d_1$ or $d_2$ from \eqref{geom} and suppose the corresponding normal inequality in Theorem~\ref{complete} holds. If $w$ is stationary and $w(x)\to1$ uniformly as $d(x)\to\infty$, then $w\equiv1$.
\end{lemma}
\begin{proof}
For any bounded smooth nondecreasing $g$ on $\R$ with bounded first two derivatives, ordinary heat comparison gives
\begin{equation}\label{dominate}
 T_r(g\circ d)\ge (T_r^0 g)\circ d\quad\text{for }r>0 ,
\end{equation}
where the right side uses line heat. To see this, let $b(r,z)=T_r^0g(z)$. Then $b_z\ge0$. Away from $d=0$, $|\nabla d|=1$, $\Delta d\ge0$ and $\partial_\nu d\le0$ on the boundary. Hence $(\partial_r-\Delta)b(r,d)=-b_z(r,d)\Delta d\le0$ and its outward derivative is nonpositive. For a direct verification across $d=0$, use $d_\epsilon=(d^2+\epsilon^2)^{1/2}$. This is convex, satisfies $\partial_\nu d_\epsilon\le0$, and $1-|\nabla d_\epsilon|^2\to0$ almost everywhere. The additional term $b_{zz}(r,d_\epsilon)(1-|\nabla d_\epsilon|^2)$ tends to zero locally in $L^1$. Passing to the weak inequality against nonnegative compactly supported tests up to the boundary proves \eqref{dominate} by \eqref{weighted}. Approximation extends it to bounded uniformly continuous nondecreasing $g$.

By \eqref{sub} the domination holds for $P_t$. Fix $0<m<1$ and apply the one-dimensional construction of Lemma~\ref{ball} in $(-J,J)$ for a sufficiently large $J$. Extend the resulting function $\psi$ by zero. Put
\[
 M=\max\psi,\qquad g(z)=\sup_{b\ge0}\psi(z-b)\quad\text{for }z\in\R .
\]
Then $m<M<1$, $g$ is uniformly continuous and nondecreasing, $g=0$ on $(-\infty,-J]$ and $g=M$ on $[J,\infty)$. Every translate in the supremum satisfies the line subsolution inequality by Dirichlet heat comparison. By monotonicity of $G$, replacing the inputs on its right by $g$ and then taking the supremum on the left proves the same inequality for $g$. Apply \eqref{dominate} after subordination to $g(\cdot-b)$ and $G(g(\cdot-b))$. It follows that $g_b(x)=g(d(x)-b)$ is a stationary subsolution for every $b\in\R$.

Choose $D_1$ with $w\ge(1+M)/2$ on $d\ge D_1$. For $b\ge D_1+J$ we have $w\ge g_b$. Whenever this order holds, take a smooth nondecreasing function $\chi$ equal to zero below $D_1$ and to one above $D_1+1$. By \eqref{damped} at elapsed time one,
\[
 w-g_b\ge e^{-L}P_1(w-g_b)
 \ge \tfrac12 e^{-L}(1-M)(P_1^0\chi)(0)>0 .
\]
Here we used \eqref{dominate} and $d\ge0$. The lower bound is independent of $b$. Uniform continuity of $g$ permits a fixed decrease in $b$ at each step. Hence $w\ge M$ everywhere. Letting $m\uparrow1$ proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{complete}]
For both distances, $d(x)\to\infty$ implies $|x|\to\infty$, so Lemma~\ref{distcomp} applies. For a star-shaped set the segment from a boundary point towards $z_0$ lies in $K$, whence $(z_0-x)\cdot\nu(x)\ge0$. For a directionally convex set the segment towards the orthogonal projection on the plane lies in $K$, giving the second inequality. Apply the result to $v$ in view of \eqref{balance}, \eqref{potid} and Lemma~\ref{farone}.
\end{proof}

\subsection*{A cavity with a narrow entrance}
In the rest of this section take $f\in C^1([0,1])$ satisfying \eqref{bist} and \eqref{potential}. We use the linear extensions of $f$ at zero and one and the corresponding $F,L,G$ of Section~\ref{sec:incoming}. To control the solution in a cavity, we minimise the energy near a function which is zero in the cavity and one beyond the surrounding shell.

Let $X=D(H^{s/2})$ with $\|h\|_X^2=\|h\|_2^2+\|H^{s/2}h\|_2^2$. We use a partition of $\Omega$ into measurable sets $D,U,V$ up to null sets. Suppose $D$ is open and admits a simultaneous bounded extension in $L^2$ and $H^1$, and $|U|<\infty$. Let $g\in H^1_{\rm loc}(\Om)$ satisfy
\begin{equation}\label{connect}
 0\le g\le1,\qquad g=0\ \text{on }D,\quad g=1\ \text{on }V,\qquad
 \lambda=|U|+\int_\Omega|\nabla g|^2\,dx<\infty .
\end{equation}
Here local $H^1$ up to the boundary means that every smooth compactly supported cutoff times $g$ belongs to $H^1(\Omega)$.

\begin{lemma}\label{min}
Assume $f\in C^1([0,1])$, \eqref{bist}, \eqref{potential} and $1/2<s<1$. Under \eqref{connect} and $g-1\in H^1(\Omega)$, there are $\lambda_0,C>0$ such that for $\lambda<\lambda_0$ there is a stationary solution $w$ with
\begin{equation}\label{near}
 w-g\in X,\qquad \|w-g\|_X^2\le C\lambda .
\end{equation}
The constants depend only on $N,s,f$ and the extension bounds for $D$.
\end{lemma}
\begin{proof}
For $0<p<2N/(N-2s)-2$ we have
\begin{equation}\label{embed}
 \|h\|_{L^{2+p}(D)}\le C_D\|h\|_X\quad\text{for }h\in X .
\end{equation}
Indeed, restriction from $\Omega$ to $D$ has norm at most one in both $L^2$ and $H^1$. Interpolate these two maps at exponent $s$ and use the extension on $D$ and Sobolev embedding \cite{AF,BL}. On $\Omega$ the interpolated norm is equivalent to $\|\cdot\|_X$, with constants depending only on $s$, since $D(H^{1/2})=H^1(\Omega)$ and $(1+r)^s$ is comparable to $1+r^s$ for $r\ge0$. This follows also by interpolation of weighted $L^2$ spaces in the spectral representation. Restriction to interior balls likewise gives compactness in $L^2_{\rm loc}(\Omega)$ for bounded sequences in $X$. Fix one such $p$ depending only on $N,s$.

Set $z=H^{1/2}(g-1)$. Then $\|z\|_2=\|\nabla g\|_2$, and the spectral theorem and conservation give
\begin{equation}\label{aff}
 g-L\mathcal Sg=(I-L\mathcal S)(g-1)=H^{s-1/2}\mathcal S z .
\end{equation}
Minimise the functional
\begin{equation}\label{energy}
 \mathcal J(h)=\tfrac12\|H^{s/2}h\|_2^2+
 (z,H^{s-1/2}h)_{L^2}+
 \int_\Omega\big(F(g)-F(g+h)\big)\,dx\quad\text{for }h\in X
\end{equation}
over a small closed ball about zero in $X$. Since $0<s-1/2<s/2$, the absolute value of the linear term is at most $\sqrt\lambda\|h\|_X$. The integrand is bounded in absolute value by $|f(g)h|+Lh^2/2$, with $f(g)$ supported in $U$ up to null sets. The same Taylor bound gives continuous differentiability on $X$.

By \eqref{bist} and \eqref{potential} the strict global maximum of $F$ is attained at one. From the endpoint derivatives and the quadratic expressions for $F$ on the two exterior rays, there are $a,C_1>0$ such that
\begin{equation}\label{pot}
 \begin{aligned}
 -F(r)&\ge a r^2-C_1|r|^{2+p},\\
 F(1)-F(1+r)&\ge a r^2,\\
 F(b)-F(b+r)&\ge a r^2-C_1|r|
 \end{aligned}
 \quad\text{for }r\in\R,\ 0\le b\le1 .
\end{equation}
For the first bound use Taylor's formula at zero and increase $C_1$ away from zero. For the second, the quotient by $r^2$ has positive limits at zero and at both infinities. The last bound follows from the quadratic growth for large $|r|$ and boundedness of $f$ on compact intervals.

Apply the three bounds on $D,V,U$, respectively. Using \eqref{embed} and $\|h\|_{L^1(U)}\le |U|^{1/2}\|h\|_2$, choose $\rho_0>0$ with $C_1 C_D^{2+p}(2\rho_0)^p\le a_0$, where $a_0=\min(a,1/2)/2$. Then
\begin{equation}\label{coercive}
 \mathcal J(h)\ge a_0\|h\|_X^2-C_2\sqrt\lambda\|h\|_X
 \quad\text{for }\|h\|_X\le2\rho_0 .
\end{equation}

Let $(h_j)$ be a minimising sequence on $\|h\|_X\le\rho_0$. By the compactness following \eqref{embed}, after extraction we have $h_j\rightharpoonup h$ in $X$ and $h_j\to h$ locally in $L^2(\Omega)$. Write $r_j=h_j-h$. Since
\[
 |F(g+h+r_j)-F(g+h)-F(g+r_j)+F(g)|\le L|h||r_j|,
\]
local convergence and the $L^2$ tail of $h$ imply $\mathcal J(h_j)=\mathcal J(h)+\mathcal J(r_j)+o(1)$. In \eqref{energy} for $r_j$ the linear term tends to zero by weak convergence. Also $\int_U |r_j|\,dx\to0$ by local convergence and $|U|<\infty$, using compact exhaustion of $\Omega$. Thus \eqref{pot} and the choice of $\rho_0$ give $\liminf_j\mathcal J(r_j)\ge0$. It follows that $h$ minimises $\mathcal J$. As $\mathcal J(h)\le\mathcal J(0)=0$, \eqref{coercive} yields $\|h\|_X\le C_2\sqrt\lambda/a_0$. For sufficiently small $\lambda$ this places $h$ inside the ball, so
\[
 (H^{s/2}h,H^{s/2}\psi)+(z,H^{s-1/2}\psi)
   =(f(g+h),\psi)\quad\text{for }\psi\in X ,
\]
where the inner products are in $L^2(\Omega)$. Taking $\psi=\mathcal S b$ for arbitrary $b\in L^2$ gives
\[
 h=\mathcal S(Lh+f(g+h))-H^{s-1/2}\mathcal S z .
\]
In view of \eqref{aff}, $w=g+h$ satisfies $w=\mathcal S G(w)$ in $L^\infty+L^2$. By monotonicity of $G$, its linear expressions on the exterior rays and $L\mathcal S1=1$,
\[
 w_-\le(L+f'(0))\mathcal S w_-,\qquad
 (w-1)_+\le(L+f'(1))\mathcal S(w-1)_+ .
\]
Both left sides are bounded by $|h|\in L^2$. Since $\|\mathcal S\|_{2\to2}\le1/L$, \eqref{bist} forces them to vanish. Thus $0\le w\le1$ and the resolvent identity proves stationarity. The bound on $\|h\|_X$ is \eqref{near}.
\end{proof}

Retain all the hypotheses of Lemma~\ref{min} except the restriction on $s$. For $0<s\le1/2$ the assumption $g-1\in H^1(\Omega)$ gives $b_g=H^s(g-1)\in L^2(\Omega)$. By spectral interpolation,
\[
 \|b_g\|_2^2\le\|g-1\|_2^{2-4s}\|\nabla g\|_2^{4s}
 \quad\text{for }0<s<1/2,\qquad
 \|b_g\|_2^2=\|\nabla g\|_2^2\quad\text{for }s=1/2 .
\]
Indeed the spectral measure of $g-1$ has total mass $\|g-1\|_2^2$ and first moment $\|\nabla g\|_2^2$. Apply H\"older's inequality to its moment of order $2s$. With $\lambda_s=|U|+\|b_g\|_2^2$, Lemma~\ref{min} holds with $\lambda_s$ in place of $\lambda$ in its smallness assumption and in \eqref{near}. To see this, replace the linear term in \eqref{energy} by $(b_g,h)_{L^2}$. This term is bounded by $\sqrt{\lambda_s}\|h\|_X$ and tends to zero on the weak remainder. The Euler equation gives $h=\mathcal S(Lh+f(g+h))-\mathcal S b_g$. Since $g-L\mathcal Sg=\mathcal S b_g$ by conservation and spectral calculus, it follows again that $w=\mathcal S G(w)$. The truncation estimates and the proof of \eqref{near} apply unchanged.

\begin{proof}[Proof of Theorems~\ref{staticcavity} and \ref{cavity}]
For the family in \eqref{annuli} put
\[
 g(x)=\min\big(1,\max(0,(r-r_-)/(r_+-r_-))\big)
 \quad\text{for }x\in\Omega_\varepsilon .
\]
In \eqref{connect} take $D=B_{r_-}(z_*)$, $U=U_\varepsilon$ and $V=\{r>r_+\}$. Then $\|g-1\|_2^2\le |B_{r_+}|$ and $\|\nabla g\|_2^2=|U_\varepsilon|/(r_+-r_-)^2$. By Lemma~\ref{min} and its variant just proved there is a stationary $w_\varepsilon$ with
$\|w_\varepsilon-g\|_X^2\le C|U_\varepsilon|^{\min(1,2s)}$.

We verify that $w_\varepsilon\to1$ at spatial infinity for each fixed $\varepsilon$. If $|x_j|\to\infty$, then for each fixed $r_0>0$ the $L^2$ norm of $1-w_\varepsilon$ on $B_{r_0}(x_j)$ tends to zero by \eqref{near}. Use the stationary formula over a fixed time $h>0$ and extend $w_\varepsilon$ by one on the obstacle. By \eqref{remote}, the value of $P_h w_\varepsilon$ at $x_j$ differs from the free convolution by $o(1)$. The convolution tends to one by the local $L^2$ convergence of translates and the integrable bounded free kernel. The reaction integral is bounded by $h\max_{[0,1]}|f|$. Letting $h\downarrow0$ gives the asserted limit.

Since $g=0$ on $D$, the integral of $w_\varepsilon^2$ over $D$ is less than $|D|$ for small $\varepsilon$. The limit at infinity and strict positivity in \eqref{damped} then give $0<w_\varepsilon<1$. Fix a compact set $D'\subset D$ and put $d=\dist(D',\partial D)>0$. For $x\in D'$ the contribution of $\Omega_\varepsilon\setminus D$ to $P_hw_\varepsilon(x)$ is at most $Chd^{-2s}$ by Lemma~\ref{remotelemma}. Extend $\ind_Dw_\varepsilon$ by zero to $\R^N$ and apply \eqref{remote} to this extension. Since the free kernel at time $h$ has $L^2$ norm $Ch^{-N/(4s)}$ by Plancherel's theorem, we obtain from \eqref{mild}
\[
 w_\varepsilon(x)\le Ch^{-N/(4s)}\|w_\varepsilon\|_{L^2(D)}
        +Chd^{-2s}+h\max_{[0,1]}|f|\quad\text{for }x\in D',\ h>0 .
\]
With $\gamma=\min(1,2s)$ and $h=|U_\varepsilon|^{2s\gamma/(N+4s)}$, we obtain
\[
 \sup_{D'}w_\varepsilon\le C_{D'}|U_\varepsilon|^{2s\gamma/(N+4s)} .
\]
For the evolution with $0<s<1$, \eqref{balance} and \eqref{potid} give \eqref{potential}. Minimality gives $0<v_\varepsilon\le w_\varepsilon<1$, and monotone convergence in \eqref{v} proves the asserted equality of the two integrals.
\end{proof}

\section{Recovery of the planar profile}\label{sec:phase}

We first determine the solution far from the obstacle on bounded time intervals. For the large-time estimate, we shall let the displacement of the wave depend on a transverse coordinate $y=x_2$. The size of the second difference in $y$ is governed by an integral of the free kernel against the derivative of the wave.

\begin{lemma}\label{spatial}
Let $K$ be compact and let $c\in\R$. If $\phi$ satisfies \eqref{wave} at speed $c$ and an entire solution $u$ satisfies \eqref{incoming}, then for every bounded closed interval $I\subset\R$,
\[
 \lim_{R\to\infty}\sup_{\substack{t\in I,\ x\in\Om\\ |x|\ge R}}
 |u(t,x)-\phi(x_1-ct)|=0 .
\]
In particular, writing $x=(x_1,x')$, one has
$u(t,x_1,x'+y_j)\to\phi(x_1-ct)$ locally uniformly in $(t,x)\in\R\times\R^N$ whenever $|y_j|\to\infty$ in $\R^{N-1}$.
\end{lemma}
\begin{proof}
Lemma~\ref{linewave} applies at every real speed. In particular $\phi$ is strictly decreasing. Let $|x_j|\to\infty$ and pass to a subsequence on which $x_{j,1}\to l\in[-\infty,\infty]$. On compact sets of translated coordinates, \eqref{remote} permits us to replace the semigroups in \eqref{mild} over the preceding unit interval by the free semigroups, with an error tending uniformly to zero. We extend the inputs by zero off the translated domains. By \eqref{smooth}, the free expressions are equicontinuous in space. Indeed, truncating the reaction integral at elapsed times below $h$ costs at most $h\|f\|_{L^\infty([0,1])}$, and the rest is uniformly Lipschitz for each $h>0$. The time modulus in Lemma~\ref{time} therefore gives locally uniform subsequential convergence of $u(t,x_j+x)$ on $\R\times\R^N$. Bounded convergence in the formula on each finite interval shows that the limit solves the free equation.

For finite $l$ the error at time $t$ from $\phi(x_1+l-ct)$ is bounded on all of $\R^N$ by the supremum in \eqref{incoming}. For $b>0$ compare the limit with $\phi(x_1+l-ct\pm b)$. On a fixed central strip their strict separation from $\phi(x_1+l-ct)$ yields both orders in the remote past. Elsewhere both values in each comparison belong to a common interval of \eqref{ends}. Applying \eqref{decayorder} from arbitrarily early times and letting $b\downarrow0$ identifies the limit as $\phi(x_1+l-ct)$. For $l=\pm\infty$, \eqref{incoming} gives uniform convergence in the remote past to $\phi(l)$. Estimate \eqref{decayorder} applied in both orders against this constant gives equality. Evaluating at $x=0$ uniformly for $t\in I$ proves the first assertion by the subsequence criterion. The second follows by applying the first on each compact set of translated variables.
\end{proof}

Set $\rho=-\phi'$. Fix a starting time $t_0\in\R$ and a sign $\sigma\in\{-1,1\}$. Write $\tau=t-t_0$ for $t\ge t_0$. For $a\in C^1([0,\infty))$ and a smooth $q:[0,\infty)\times\R\to\R$ put
\begin{equation}\label{phase}
 z_\sigma=x_1-ct-\sigma\big(a(\tau)+q(\tau,y)\big),\qquad
 \Phi_\sigma(t,x)=\phi(z_\sigma)\quad\text{for }t\ge t_0,\ x\in\R^N .
\end{equation}
In \eqref{kernel} the free operator $A_0$ on functions of $x_1,x_2$ reduces by the heat formula to the two-dimensional operator. For $r\ne0$ and $z\in\R$ define
\[
 F_r(z)=C_{2,s}\int_\R\frac{\phi(z+l)}{(l^2+r^2)^{1+s}}\,dl,\qquad
 K_z(r)=-F_r'(z)=C_{2,s}\int_\R\frac{\rho(z+l)}{(l^2+r^2)^{1+s}}\,dl .
\]
Since $\int_\R\rho=1$, dominated convergence yields $|r|^{2+2s}K_z(r)\to C_{2,s}$ as $|r|\to\infty$ for each fixed $z$. At zero we use $K_z(r)\le C\|\rho\|_\infty |r|^{-1-2s}$. Thus the second moment of $K_z$ is finite precisely when $s>1/2$.

\subsection*{The transverse second moment}
Throughout this subsection $1/2<s<1$. By Tonelli's theorem and scaling,
\begin{equation}\label{B}
 \begin{aligned}
 B(z)&=\frac12\int_\R r^2K_z(r)\,dr
      =b\int_\R\rho(z+l)|l|^{1-2s}\,dl\quad\text{for }z\in\R,\\
 b&=\frac{C_{2,s}}2\int_\R\frac{r^2}{(1+r^2)^{1+s}}\,dr .
 \end{aligned}
\end{equation}
We claim that some constants $b_0>0$ and $k\ge1$ satisfy
\begin{equation}\label{Bbounds}
 B\ge b_0\rho,\qquad |B'|\le kB\quad\text{on }\R,\qquad
 \lim_{|z|\to\infty}B(z)=0 .
\end{equation}
Indeed, integrating over $|z+l|\le1$ gives $B(z)\ge C^{-1}(1+|z|)^{1-2s}$. The first bound follows by \eqref{wavebounds}. The integral over $|l|\le1$ tends to zero by the decay of $\rho$, and on $|l|>1$ we use dominated convergence in the variable $z+l$. By \eqref{wavebounds} the derivative of the integral over $|l|\le1$ is $O((1+|z|)^{-1-2s})$. In the other integral we transfer the derivative to $|l|^{1-2s}$ by integration by parts. The boundary terms are bounded by $C(\rho(z-1)+\rho(z+1))$ and the integral by $CB(z)$. These estimates give \eqref{Bbounds}.

\begin{lemma}\label{phaseerror}
Given $M,Y,\epsilon>0$, there exist smooth nonnegative functions $q$ on $[0,\infty)\times\R$ and $E$ on $[0,\infty)$ with
\begin{equation}\label{qgoal}
 \begin{gathered}
 q(0,y)\ge M\ \text{for }|y|\le Y,\qquad 0\le q\le M+1,\\
 \|q(\tau,\cdot)\|_\infty\to0\ \text{as }\tau\to\infty,\qquad
 \int_0^\infty E(\tau)\,d\tau<\epsilon
 \end{gathered}
\end{equation}
such that for every $a$ in \eqref{phase},
\begin{equation}\label{signedphase}
 \sigma\big(\partial_t\Phi_\sigma+A_0\Phi_\sigma-f(\Phi_\sigma)\big)
 \ge a'(\tau)\rho(z_\sigma)-E(\tau)
 \quad\text{for }\tau\ge0,\ x\in\R^N .
\end{equation}
\end{lemma}

\begin{proof}
For $T_0\ge1$, $\gamma\ge1$ and $0<\beta\le\min(1,2b_0)$ put $T=T_0+\tau$, $\alpha=\beta/\gamma$ and $H_*=\exp(k(M+1))-1$. Define
\begin{equation}\label{Q}
 Q(\tau,y)=H_*(T_0/T)^\alpha e^{-y^2/(\gamma T)},\qquad
 q(\tau,y)=k^{-1}\log(1+Q(\tau,y))\quad\text{for }\tau\ge0,\ y\in\R .
\end{equation}
Below $C_M$ may also depend on $s$ and $f$. Differentiation gives $|\partial_y^j q|\le C_M T^{-j/2}$ for $1\le j\le3$. We first show, with $z=z_\sigma$, that
\begin{equation}\label{expand}
 \begin{split}
 \sigma\big(\partial_t\Phi_\sigma+A_0\Phi_\sigma-f(\Phi_\sigma)\big)
  &=(a'+q_\tau)\rho(z)-B(z)q_{yy}+\sigma B'(z)q_y^2+\mathcal R,\\
 |\mathcal R|&\le C_M T^{-s-1/2}.
 \end{split}
\end{equation}

Put $d_r=q(\tau,y+r)-q(\tau,y)$ for $r\in\R$.
Subtracting the one-dimensional operator at $z$ and pairing the increments $r$ and $-r$ in \eqref{kernel}, we obtain
\[
 A_0\Phi_\sigma(t,x)-D_s\phi(z)
 =C_{2,s}\iint\limits_{\R\times(0,\infty)}
 \frac{2\phi(z+l)-\phi(z+l-\sigma d_r)-\phi(z+l-\sigma d_{-r})}
      {(l^2+r^2)^{1+s}}\,dl\,dr .
\]
The numerator is $O(r^2)$ near the origin by the bounded second derivatives of $\phi$ and $q$. Thus the integral converges absolutely. Integrating first in $l$ gives the symmetric integral of $F_r(z)-F_r(z-\sigma d_r)$ over $r\in\R$. For the Taylor remainder we use
\[
 \|F_r^{(j)}\|_\infty
 \|F_r^{(j)}\|_\infty\le C|r|^{-2-2s}=:L_r
 \quad\text{for }r\ne0,\ j=1,2,3 .
\]
For $0<|r|\le1$ and $j=1,2$, differentiating the profile gives the sharper integrable moment bound $|r|^2\|F_r^{(j)}\|_\infty\le C|r|^{1-2s}$. For $j=3$ in that range put two derivatives on the profile and one on the kernel. For $|r|\ge1$ we leave one derivative on $\phi$ and transfer the others to the kernel, using $\|\phi'\|_1=1$.

For $|r|\le\sqrt T$, Taylor's formula for $F_r$ and $q$ gives
\[
 F_r(z)-F_r(z-\sigma d_r)
 =\sigma F'_r(z)(rq_y+r^2 q_{yy}/2)
   -F''_r(z)r^2 q_y^2/2+O(C_M L_r|r|^3 T^{-3/2}).
\]
The odd term cancels. The integrated remainder is bounded by $C_M T^{-s-1/2}$, since $\int_0^{\sqrt T} L_r r^3\,dr\le C T^{1-s}$. On $|r|>\sqrt T$ both the exact difference and the two even terms are bounded in absolute value by $C_M L_r(1+r^2/T)$. Their integral has the same bound. By scaling in $r$ and \eqref{B},
\[
 -\tfrac12\int_\R r^2 F'_r(z)\,dr=B(z),\qquad
 -\tfrac12\int_\R r^2 F''_r(z)\,dr=B'(z).
\]
Using \eqref{wave} now gives \eqref{expand}.

Fix $Z>1$ and choose $\gamma\ge\max(1,4\max_{[-Z,Z]} B/\rho)$. For $|z|\le Z$, set $\mu=B(z)/\rho(z)$. By \eqref{Bbounds} and \eqref{Q},
\[
 Q_\tau-\mu Q_{yy}
 =\frac{Q}{\gamma T}
 \left(2\mu-\beta+\frac{y^2}{T}(1-4\mu/\gamma)\right)\ge0 .
\]
Since $q_{yy}+kq_y^2=Q_{yy}/(k(1+Q))$, the three terms $\rho q_\tau-B q_{yy}+\sigma B'q_y^2$ have nonnegative sum on this interval. Direct differentiation of \eqref{Q} gives
\[
 (q_\tau)_-+|q_{yy}|+q_y^2\le
 \frac{C_M}{\gamma T}(T_0/T)^\alpha\quad\text{for }\tau\ge0,\ y\in\R .
\]
Putting $m_Z=\sup_{|z|>Z}(\rho(z)+B(z))$, we can therefore take
\[
 E(\tau)=C_M\left(T^{-s-1/2}+
 \frac{m_Z}{\gamma T}(T_0/T)^\alpha\right)\quad\text{for }\tau\ge0 .
\]
Its integral is at most $C_M(T_0^{1/2-s}/(s-1/2)+m_Z/\beta)$. Fix $\beta$ first, increase $Z$ and choose $\gamma$ as above. By \eqref{Bbounds} we can make the second term arbitrarily small. Increasing $T_0$ then controls the first term and gives the required lower bound on $[-Y,Y]$ by \eqref{Q}.
\end{proof}

\subsection*{The transverse integral for small powers}
For $0<s\le1/2$ the second moment of $K_z$ is infinite, so we retain the integral in the transverse variable and allow the width of the displacement to vary with time. Given a smooth function $b$ on $[t_0,\infty)\times\R^N$, write $\Psi_\sigma=\Phi_\sigma+\sigma b$.

\begin{lemma}\label{smallphase}
Let $0<s\le1/2$ and $M,Y,\epsilon>0$. There exist a smooth $q\ge0$, a continuous $E\ge0$ and a smooth $b$ satisfying \eqref{qgoal}, $0\le b\le\epsilon$ and $\|b(t,\cdot)\|_\infty\to0$ as $t\to\infty$, such that
\begin{equation}\label{smallsgn}
 \sigma(\partial_t\Psi_\sigma+A_0\Psi_\sigma-f(\Psi_\sigma))
 \ge a'(\tau)\rho(z_\sigma)-E(\tau)
 \quad\text{for }\tau\ge0,\ x\in\R^N
\end{equation}
for every $C^1$ function $a$ satisfying $|a|\le1$ in \eqref{phase}.
\end{lemma}
\begin{proof}
Put $\lambda=1+2s$ and define
\[
 m(\ell)=\begin{cases}\ell^{-\lambda}&\text{if }2s<1,\\
 \ell^{-2}\log \ell&\text{if }2s=1,\end{cases}
 \quad\text{for }\ell\ge4,\qquad
 G_0(p)=(1+p^2)^{-1/2}\quad\text{for }p\in\R .
\]
For parameters $\beta,\gamma>0$ and $\ell_0\ge4$ solve
\[
 \ell'=\gamma \ell m(\ell),\qquad A_*'=-\beta A_*m(\ell)\quad\text{for }\tau\ge0,\qquad
 \ell(0)=\ell_0,\quad A_*(0)=M+1 .
\]
Then $\ell\to\infty$ and $A_*=(M+1)(\ell_0/\ell)^{\beta/\gamma}\to0$. Write $p=y/\ell$, $D_*=A_*m(\ell)$ and $q=A_*G_0(p)$. It follows that
\begin{equation}\label{lowwidth}
 q_\tau=D_* G_0(p)\left(-\beta+\frac{\gamma p^2}{1+p^2}\right),\qquad
 \int_0^\infty D_*\,d\tau=(M+1)/\beta\quad\text{for }\tau\ge0,\ y\in\R .
\end{equation}
A sufficiently large $\ell_0$ gives $q(0,y)\ge M$ for $|y|\le Y$.

The two factors in \eqref{lowwidth} have different effects. Increasing $\ell$ spreads the displacement in $y$, while decreasing $A_*$ reduces its maximum, as illustrated in Figure~\ref{figwidth}.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\begin{scope}[x=.63cm,y=2.20cm]
 \fill[region] (-.625,0) rectangle (.625,1);
 \draw[-{Stealth[length=1.4mm]}] (-5.1,0) to (5.45,0) node[right] {$p$};
 \draw[-{Stealth[length=1.4mm]}] (0,-.07) to (0,1.18) node[above] {$G_0$};
 \draw[guide] (-.625,0) to (-.625,1.06);
 \draw[guide] (.625,0) to (.625,1.06);
 \draw[sea,line width=1pt] plot[domain=-5:5,samples=95,smooth] (\x,{1/sqrt(1+\x*\x)});
 \draw[accent,line width=.9pt] plot[domain=-.625:.625,samples=25] (\x,{1/sqrt(1+\x*\x)});
 \node at (0,-.23) {(a) The interval used for concavity};
\end{scope}
\begin{scope}[shift={(7.45,0)},x=.62cm,y=2.20cm]
 \draw[-{Stealth[length=1.4mm]}] (-5.1,0) to (5.37,0) node[right] {$p$};
 \draw[-{Stealth[length=1.4mm]}] (0,-.07) to (0,1.18);
 \draw[sea,line width=.95pt] plot[domain=-5:5,samples=95,smooth] (\x,{1/sqrt(1+\x*\x)});
 \draw[accent,line width=.95pt,dashed] plot[domain=-5:5,samples=95,smooth] (\x,{1/sqrt(1+(\x/3)^2)});
 \node[accent] at (3.1,1.01) {$G_0(p/3)$};
 \node[sea] at (-2.35,.157) {$G_0(p)$};
 \node at (0,-.23) {(b) A threefold increase in width};
\end{scope}
\end{tikzpicture}
\caption{The function $G_0(p)=(1+p^2)^{-1/2}$. The shaded interval is $[-5/8,5/8]$. In (b) both curves are divided by their respective maxima to show the change of scale.}
\label{figwidth}
\end{figure}

For $0<\alpha<2s$ the functions $K_z$ and $F_r$ defined after \eqref{phase} satisfy
\[
 K_z(r)\le C |r|^{-1-\lambda},\qquad
 \|F_r''\|_\infty\le
 \begin{cases}
 C |r|^{-2-2s+\alpha}&\text{for }0<|r|\le1,\\
 C |r|^{-3-2s}&\text{for }|r|\ge1 .
 \end{cases}
\]
The first bound follows from $\|\rho\|_1=1$. For the second put one derivative on the kernel and one on the profile. At small $r$, subtract $\rho(z)$ inside the integral against the odd derivative of the kernel and use Lemma~\ref{linewave}. At large $r$, use $\|\rho\|_1=1$ again. Taylor expansion in $d_r=q(\tau,y+r)-q(\tau,y)$ gives, for $z=z_\sigma$,
\begin{equation}\label{lowdisp}
 \begin{aligned}
 \sigma(\partial_t\Phi_\sigma+A_0\Phi_\sigma-f(\Phi_\sigma))
   &=(a'+q_\tau)\rho(z)+I_z+\mathcal R,\\
 I_z&=\int_0^\infty K_z(r)
 \big(2q(\tau,y)-q(\tau,y+r)-q(\tau,y-r)\big)\,dr,\\
 |\mathcal R|&\le C_M A_* \ell^{-2}.
 \end{aligned}
\end{equation}
Indeed, $|d_r|\le A_* |r|/\ell$ and $\int_0^\infty r^2\|F''_r\|_\infty\,dr<\infty$. For the linear term near zero use $K_z(r)\le C\|\rho\|_\infty |r|^{-1-2s}$. Pairing opposite increments in \eqref{kernel} is justified by $C^{1,\alpha}$ regularity and $1+\alpha>2s$.

We claim that, with constants $c_1,C_1>0$ independent of $Z\ge2$,
\begin{equation}\label{dispbounds}
 |I_z|\le C_1D_* G_0(p)\quad\text{for all }p,z,\qquad
 I_z\ge c_1D_*\quad\text{for }|p|\le1/8,\ |z|\le Z ,
\end{equation}
provided $\ell_0$ is sufficiently large depending on $Z$. Put $P=(1+p^2)^{1/2}$. For $r\le \ell P/2$ the second difference is bounded by $C A_* r^2/(\ell^2P^3)$ since $G_0''(p)=(2p^2-1)(1+p^2)^{-5/2}$. Integrating with the two bounds for $K_z$ gives a bound of
$C A_* \ell^{-2}P^{-3}$ times $(\ell P)^{2-\lambda}$ if $\lambda<2$, or times $1+\log(\ell P)$ if $\lambda=2$. The rest contributes at most $C A_*(\ell P)^{-\lambda}$. This proves the upper bound.

For $|p|\le1/8$ and $r\le \ell/2$, the negative of $G_0''$ has a positive minimum on $[-5/8,5/8]$. Thus the second difference is at least $c A_*r^2/\ell^2$. For $r\ge \ell/2$ it is nonnegative by monotonicity in $|p|$. For $|z|\le Z$ and $r\ge 2Z+2$, restriction to $|z+\xi|\le1$ in the integral defining $-F'_r(z)$ gives $K_z(r)\ge c r^{-1-\lambda}$, since $\int_{-1}^1\rho(\xi)\,d\xi>0$. Integrating from $2Z+2$ to $\ell/2$ proves the lower bound in \eqref{dispbounds} once $\ell_0$ is large. At $\lambda=2$ take $\ell_0\ge(4Z+4)^2$ so the logarithmic integral is at least $(\log \ell)/2$.

Choose $\beta>0$ with $\beta\|\rho\|_\infty<c_1/2$. For fixed $Z$ choose $\gamma$ so large that $(\gamma/65-\beta)\min_{[-Z,Z]}\rho\ge C_1$. By \eqref{lowwidth} and \eqref{dispbounds},
\[
 q_\tau\rho(z)+I_z\ge
 \begin{cases}
 0 &\text{for }|z|\le Z,\\
 -C_2D_* &\text{for }|z|>Z ,
 \end{cases}
\]
where $C_2$ is independent of $Z,\gamma,\ell_0$. To absorb the latter term, choose a smooth $0\le\chi\le1$ on $\R$ equal to zero for $|r|\le1/2$ and to one for $|r|\ge3/4$. Choose $C_3$ with $4\kappa C_3>C_2$ and set
\[
 b(t,x)=C_3D_*(\tau)\chi((x_1-ct)/Z)\quad\text{for }t\ge t_0,\ x\in\R^N .
\]
For $Z$ large compared with $M+2$, $b=C_3D_*$ when $|z_\sigma|>Z$. On the support of $b$ the wave is within $\delta/2$ of an endpoint. Take $\ell_0$ large enough that $\|b\|_\infty\le\min(\delta/2,\epsilon)$. By \eqref{ends} the signed reaction contribution is then at least $4\kappa b$. By scaling in \eqref{kernel} and $|D_*'|\le(\beta+2\gamma)m(\ell)D_*$,
\[
 |\partial_t b|+|A_0b|
 \le C_4 D_*\big(Z^{-1}+Z^{-2s}+(\beta+2\gamma)m(\ell)\big)\quad\text{for }t\ge t_0,\ x\in\R^N .
\]
Combining this bound with \eqref{lowdisp} gives \eqref{smallsgn} with $E$ equal to the right-hand side above plus $C_M A_*\ell^{-2}$. Since $m$ decreases on $[4,\infty)$, it follows from \eqref{lowwidth} that
\[
 \int_0^\infty E(\tau)\,d\tau
 \le \frac{M+1}{\beta}
 \left[C_4\big(Z^{-1}+Z^{-2s}+(\beta+2\gamma)m(\ell_0)\big)
       +C_M\sup_{\ell\ge \ell_0}\frac{\ell^{-2}}{m(\ell)}\right].
\]
Here $C_4$ is independent of $Z,\gamma,\ell_0$. With $\beta$ and $C_3$ fixed, choose $Z$ large and then $\gamma$ as above. In the last term $\ell^{-2}/m(\ell)$ equals $\ell^{2s-1}$ for $2s<1$ and $1/\log \ell$ for $2s=1$. We may therefore choose $\ell_0$ so large that the integral is less than $\epsilon$ and all preceding bounds hold.
\end{proof}

\subsection*{Data prescribed at a finite time}
We return to $0<s<1$.

\begin{lemma}\label{halflineinit}
Suppose $U$ satisfies \eqref{tailcondition}. Then $D_U(t)\to0$ as $t\to\infty$, and $(v-U(t,\cdot))_+\to0$ locally uniformly on $\Om$. For every $p\in(0,1)$ and every $l\in\R$ there are $t_p,R_p$ such that
\begin{equation}\label{behind}
 U(t,x)\ge1-p\quad\text{for }t\ge t_p,\ |x|\ge R_p,\ x_1\le l .
\end{equation}
\end{lemma}
\begin{proof}
Choose $0<\varepsilon<\delta$ and $t_\varepsilon$ with $D_U(t_\varepsilon)<\varepsilon$. Take a ball containing $K$ outside which the error is at most $\varepsilon$ almost everywhere. Let $V$ be the free solution from the same data there and the exact wave in the ball at $t_\varepsilon$. At each fixed $t>t_\varepsilon$ we have
\[
 U(t,x)-V(t,x)\longrightarrow0\quad\text{as }|x|\to\infty .
\]
Indeed the difference has this property initially. The semigroups preserve it at each positive time by \eqref{remote} and the free kernel tail. The Lipschitz bound on $f$ and bounded convergence therefore propagate the property through each Picard iterate of \eqref{mild}. The iterates converge uniformly on finite intervals by the exponential series estimate.

For $\tau=t-t_\varepsilon$ write $p(\tau)=\varepsilon e^{-\kappa\tau}$ and $a(\tau)=B\int_0^\tau p(r)\,dr$. In free space the functions
\[
 \phi(x_1-ct-\sigma a(\tau))+\sigma p(\tau)
 \quad\text{for }\tau\ge0,\quad \sigma\in\{-1,1\}
\]
give lower and upper bounds for $V$, respectively. The signed residual divided by $p$ is $B\rho-\kappa-f'(\zeta)$ at the shifted argument, with $\zeta$ between the profile and its perturbation. Use \eqref{ends} in both tails and take $B$ large on the compact remaining interval. We obtain $D_U(t)\le(1+B\|\phi'\|_\infty/\kappa)\varepsilon$ for all $t\ge t_\varepsilon$. This proves the first assertion.

Choose $m\in(1-p,1)$ with $f>0$ on $[m,1)$ and apply Lemma~\ref{ball}. Put $h=\|\psi\|_\infty$ and $\eta=(1-h)/3$. Fix $t_*$ with $D_U(t_*)<\eta$ and $\phi(l+2R_0-ct_*)>1-\eta$. For $x_1\le l$ and sufficiently large $|x|$, the whole ball centred at $x-y_0$ of radius $R_0$ is in $\Omega$, and $U(t_*,\cdot)\ge1-2\eta>h$ there. The stationary subsolution $\psi_{x-y_0}$ proves \eqref{behind} by comparison.

Choose one such centre far to the left of $K$. By comparison of time translates the solution starting from this fixed $\psi_{x-y_0}$ is increasing and lies below $U(t_*+\cdot,\cdot)$. Its limit $w$ is stationary by bounded convergence and positive by \eqref{damped}. Lemma~\ref{ball} gives $w\ge m$ outside a ball since the chosen centre belongs to the unbounded component of the admissible centres.

Put $a=\liminf_{|x|\to\infty}w(x)$. For $0<\epsilon<m$ we have $w\ge a-\epsilon$ outside a fixed ball. By Lemma~\ref{remotelemma}, the $P_t$ mass of this ball tends to zero as $|x|\to\infty$ for each $t>0$. From $w=\mathcal S G(w)$ and monotonicity of $G$ it follows that $a\ge G(a-\epsilon)/L$. Letting $\epsilon\downarrow0$ gives $f(a)\le0$. Since $a\ge m$ and $f>0$ on $[m,1)$, we conclude that $a=1$. Minimality gives $w\ge v$. Dini's theorem applied to the increasing solution on compact sets proves the remaining assertion.
\end{proof}

The same comparison with a translated wave gives an estimate for the time needed to enlarge a ball on which a solution has reached a specified value. The estimate quantifies the interior propagation considered in \cite[Lemma 5.2 and Remark 5.3]{BHM}.

\begin{lemma}\label{expandball}
Let $0<\eta<1$ satisfy $f>0$ on $[\eta,1)$ and let $0<d<c$. For all sufficiently large $T$ there is $R_*(T)>dT$ with the following property. Let $R\ge R_*(T)$ and $B_{2R}(z)\subset\Omega$. If a solution $U$ on $[t_0,t_0+T]$ satisfies $U(t_0,\cdot)\ge\eta$ almost everywhere in $B_R(z)$, then
\[
 U(t_0+T,x)>\eta\quad\text{for }x\in\overline B_{R+dT}(z).
\]
The choices of $T$ and $R_*(T)$ depend only on $N,s,f,\phi,\eta,d$ and, for the radius, on $T$.
\end{lemma}
\begin{proof}
Let $V$ solve the equation on the line with initial value $\eta\ind_{(-\infty,0)}$. For fixed $t>0$, $V(t,r)\to b(t)$ as $r\to-\infty$, where $b'=f(b)$ and $b(0)=\eta$. Indeed the translates of the initial function converge pointwise to $\eta$, and bounded convergence in each Picard iterate of \eqref{mild} gives the assertion. Since $b(t)\uparrow1$, for some $0<\varepsilon<\delta$ and $t_*>0$ one has $V(t_*,r)>1-\varepsilon$ for all sufficiently negative $r$. Consequently $V(t_*,r)\ge\phi(r+A)-\varepsilon$ on $\R$ for a sufficiently large $A$. As in the proof of Lemma~\ref{halflineinit}, for $p(\tau)=\varepsilon e^{-\kappa\tau}$ and a sufficiently large fixed $B$,
\[
 V(t_*+\tau,r)\ge\phi\left(r-c\tau+A+B\int_0^\tau p(l)\,dl\right)-p(\tau)
 \quad\text{for }\tau\ge0,\ r\in\R .
\]
Since $d<c$, we obtain $\inf_{r\le dT} V(T,r)>\eta$ for all sufficiently large $T$.

Fix such a $T$ and translate the initial time to zero. By comparison it suffices to start from $\eta\ind_{B_R(z)}$. If the assertion fails, take $R_j\to\infty$, centres $z_j$, domains $\Omega_j$ and points $x_j\in\overline B_{R_j+dT}(z_j)$ giving values at most $\eta$ at time $T$. In coordinates centred at $x_j$ the domains contain $B_{R_j-dT}$. Set $l_j=R_j-|x_j-z_j|\ge-dT$ and pass to a subsequence with $l_j\to l\in[-dT,\infty]$. If $l=+\infty$, the translated data tend pointwise to $\eta$. Otherwise, on a further subsequence $(x_j-z_j)/|x_j-z_j|\to e$ for a unit vector $e$, and the data tend almost everywhere to $\eta\ind_{\{x\cdot e< l\}}$. This follows by expanding $|x+x_j-z_j|^2<R_j^2$ and dividing by $2|x_j-z_j|$.

By \eqref{remote}, for each fixed positive time and spatial point the heat terms in the translated mild formula may be replaced by their free counterparts with an error tending to zero. Extend the inputs by zero and apply bounded convergence in each Picard iterate, using the uniform exponential series estimate on $[0,T]$. Thus the values at time $T$ at the origin converge to $b(T)$ if $l=+\infty$ and to $V(T,-l)$ otherwise. Both numbers exceed $\eta$, which proves the assertion.
\end{proof}

We next compare \eqref{phase} with any solution $U$ as in Lemma~\ref{halflineinit}, outside a fixed ball. Choose $\delta,\kappa>0$ as in \eqref{ends} and $D>1$ so that $\phi(D)<\delta$ and $\phi(-D)>1-\delta/2$. Take a smooth function $\xi$ on $\R^N$, with $0\le\xi\le1$, equal to one on $B_{1/2}$ and zero outside $B_{3/4}$. Put
\[
 h_R(x)=\delta H_0(x/R)+2\xi(x/R)
 \quad\text{for }x\in\R^N .
\]
Here $H_0$ is the function used in \eqref{slowweight}, with $\omega=N-1+2s$. Let $C_*$ bound the coefficient in \eqref{extsub} for inputs of norm at most four. By the free estimate $|A_0H_0|\le C H_0$ in the proof of Lemma~\ref{lowincoming} and the bound $|A_0\xi(X)|\le C|X|^{-N-2s}$ for $|X|\ge1$, we have for all large $R$
\begin{equation}\label{hest}
 |A_0 h_R(x)|+C_*|x|^{-\omega}\le\kappa h_R(x)
 \quad\text{for }|x|\ge R .
\end{equation}
In fact the operator terms cost at most $C_\delta R^{-2s}h_R(x)$ by scaling, and $|x|^{-\omega}\le C_\delta R^{-\omega}h_R(x)$ there. We take $R\ge D_0$ from Lemma~\ref{extdefect}.

Fix such an $R$ with $K\subset B_{R/4}$ and $v\ge1-\delta/4$ on $|x|\ge R/2$, using Lemma~\ref{farone}. By Lemma~\ref{halflineinit} we may take $t_0>t_i+2$ so large that
\begin{equation}\label{annulus}
 U(t,x)\ge1-\delta/2
 \quad\text{for }t\ge t_0,\quad R/2\le |x|\le R .
\end{equation}
For $s>1/2$ put $\Psi_\sigma=\Phi_\sigma$ and $b=0$, and for $s\le1/2$ take $\Psi_\sigma$ from Lemma~\ref{smallphase} with $\epsilon\le\delta/2$. We choose $Z$ there so large that $b=0$ when $|z_\sigma|\le D$. We use
\begin{equation}\label{exbar}
 W_\sigma(t,x)=\Psi_\sigma(t,x)+\sigma(h_R(x)+p(\tau))\quad\text{for }t\ge t_0,\ x\in\R^N .
\end{equation}
For $s>1/2$ take $q,E$ from Lemma~\ref{phaseerror}. For $s\le1/2$ take $q,b,E$ from Lemma~\ref{smallphase} as above. We also allow $q=b=E=0$. Let $d\ge2R$ and $p_0>0$ satisfy $p_0+\int_0^\infty E(\tau)\,d\tau\le\delta/2$. For $C_0>0$ and a prescribed $a(0)\ge0$ define $p,a$ by

\begin{equation}\label{ode}
 \begin{gathered}
 p'=-\kappa p+E,\quad p(0)=p_0,\qquad
 a'=C_0(p+J_d),\quad a(0)\ge0,\\
 J_d(\tau)=\delta R^\omega(d+c\tau/2)^{-\omega}
 \quad\text{for }\tau\ge0 .
 \end{gathered}
\end{equation}

\begin{lemma}\label{outside}
There is a constant $C_0$ depending only on $f$ and the wave for which the following holds. In the case of Lemma~\ref{smallphase} with $q\not\equiv0$, suppose $a\le1$. Fix $\sigma\in\{-1,1\}$ and assume
\begin{equation}\label{strip}
 |z_\sigma|\le D\ \Longrightarrow\ x_1\ge d+c\tau/2
 \quad\text{for }\tau\ge0,\ x\in\R^N .
\end{equation}
If $W_\sigma$ from \eqref{exbar} satisfies $\sigma(W_\sigma-U)\ge0$ at $t=t_0$ on $|x|\ge R$, this order holds on $\overline\Omega$ for all $t\ge t_0$.
\end{lemma}

\begin{proof}
By \eqref{ode}, $0\le p\le\delta/2$. Since $h_R\ge2$ on $B_{R/2}$ and $h_R\ge\delta/2$ on $B_R$, \eqref{annulus} gives the lower comparison on $|x|\le R$. For the upper sign, at fixed $y$ the value of $x_1$ at which $z_{+1}=-D$ is at least $R$ by \eqref{strip}. Hence $\Phi_{+1}\ge\phi(-D)>1-\delta/2$ on $|x|\le R$, which proves the upper comparison. On $|x|\ge R$, \eqref{smallsgn} and \eqref{ode} give
\[
 \sigma(\partial_t W_\sigma+A_0 W_\sigma-f(W_\sigma))
 \ge a'\rho(z_\sigma)-\kappa p+A_0h_R-f'(\zeta)(h_R+p)\quad\text{for }t\ge t_0,\ |x|\ge R ,
\]
for some $\zeta$ between $\Psi_\sigma$ and $W_\sigma$. When $|z_\sigma|>D$, \eqref{ends} gives $f'(\zeta)\le-4\kappa$. In the other case $h_R\le J_d$ by \eqref{strip}, and we take $C_0\min_{[-D,D]}\rho\ge L+2\kappa$. It follows from \eqref{hest} in both cases that the signed expression on the left is at least $C_*|x|^{-\omega}$.

To apply this inequality to the Neumann problem, let $r>0$ be a time increment. The free semigroup expansion and \eqref{extsub} give, uniformly on $|x|\ge R$ and bounded time intervals,
\[
 \sigma\big(W_\sigma(t+r,\cdot)-P_r W_\sigma(t,\cdot)
                    -r f(W_\sigma(t,\cdot))\big)(x)\ge-o(r).
\]
Here $W_\sigma$ in the free expansion is defined on all of $\R^N$. For $s>1/2$ use the bounded second derivatives in space. For $s\le1/2$ use the uniform $C^{1,\alpha}$ estimate from Lemma~\ref{linewave} for any $0<\alpha<2s$ and the mollification argument of Lemma~\ref{lowincoming}. In both cases the time derivative is norm continuous and \eqref{gen} gives a norm-continuous generator on each compact time interval, so the remainders are uniform. To keep the reaction monotone, use the equivalent expression with $e^{-Lr}P_r W_\sigma$ and $rG(W_\sigma)$ in place of $P_r W_\sigma$ and $r f(W_\sigma)$. The change is $o(r)$ by \eqref{remote} and free strong continuity.

For $U$, the damped formula gives the corresponding equality up to $o(r)$. Indeed, on $|x|\ge R$ the needed uniform spatial modulus follows from the regularity proved using \eqref{heatsecond}. The proof of Lemma~\ref{time} gives the time modulus uniformly on such intervals. Extend $G(U)$ by zero on $K$. For $|x|\ge R$ use uniform continuity on $|x|\ge3R/4$ for increments of length below $R/4$, and the free heat tail bound for the other increments. By \eqref{remote} this gives $P_rG(U(t,\cdot))=G(U(t,\cdot))+o(1)$ uniformly there. Time continuity now gives the claimed expansion.

Set $m(t)=\sup_{\overline\Omega}[\sigma(U-W_\sigma)(t,\cdot)]_+$. Since $G$ is increasing and the inner order holds, subtraction yields
\[
 m(t+r)\le(1+r\operatorname{Lip}(G))m(t)+o(r).
\]
Dividing any finite interval into equal subintervals and iterating from $m(t_0)=0$ gives $m=0$ as the mesh tends to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
We first bound both displacements by a fixed constant. Set $q=b=E=0$ and choose $0<p_0<\delta/2$ with $C_0p_0<c/2$. By Lemma~\ref{farone} we may increase $R$ so that $v>1-p_0/2$ on $|x|\ge R$. Then choose $d\ge2R$ with $d>D$ and $C_0(p_0+J_d(0))\le c/2$. Fix $Z_0>0$ with $\phi(Z_0)<p_0$. We claim that for all sufficiently large $t_0$,
\[
 U(t_0,x)\ge1-p_0
 \quad\text{for }|x|\ge R,\ x_1\le2d+Z_0 .
\]
Apply \eqref{behind} with $p=p_0$ and $l=2d+Z_0$. The remaining points with $R\le |x|\le\max(R,R_{p_0})$ form a compact region. There $v>1-p_0/2$, so the local assertion of Lemma~\ref{halflineinit} proves the claim. Increase $t_0$ also to secure $D_U(t_0)<p_0/2$.

For the lower bound take $a(0)=ct_0-2d\ge0$. At $t_0$ the preceding estimate gives the order up to $x_1=2d+Z_0$, and beyond this plane $W_{-1}\le0$. Since $a'\le c/2$, \eqref{strip} holds. For the upper bound choose $a(0)$ large enough that $W_1\ge U$ at $t_0$. This follows outside a compact set by the bound on $D_U(t_0)$ for every nonnegative shift and on the compact set by letting the shift grow. Condition \eqref{strip} follows from $ct_0\ge2d$. Since $\omega>1$, \eqref{ode} gives
\begin{equation}\label{ashift}
 \int_0^\infty a'(\tau)\,d\tau=
 C_0\left(\frac{p_0+\int_0^\infty E(\tau)\,d\tau}{\kappa}
       +\frac{2\delta R^\omega d^{1-\omega}}{c(\omega-1)}\right).
\end{equation}
Thus Lemma~\ref{outside} gives a finite $M>0$ such that, with $p_*(t)=p_0e^{-\kappa(t-t_0)}$,
\begin{equation}\label{firsttrap}
 \phi(x_1-ct+M)-h_R-p_*(t)\le U(t,x)
 \le\phi(x_1-ct-M)+h_R+p_*(t)
 \quad\text{for }t\ge t_0,\ x\in\Om .
\end{equation}

Keep this $R$ and $M$ fixed. Given $0<\eta<1$, choose new $p_0,\epsilon>0$ sufficiently small and $d$ sufficiently large that $p_0+\epsilon\le\delta/2$ and the right side of \eqref{ashift} is below $\eta$ whenever $\int_0^\infty E(\tau)\,d\tau\le\epsilon$. Start again at a later time $t_1$ with $p_*(t_1)\le p_0$ and $ct_1\ge d+D+M+2$. Use $t_1$ in place of $t_0$ in \eqref{phase} and take $a(0)=0$. By Lemma~\ref{halflineinit} take $t_1$ large enough that $D_U(t_1)<p_0/2$. Then $|U(t_1,x)-\phi(x_1-ct_1)|\le p_0$ outside some $B_Y$.

Apply Lemma~\ref{phaseerror} for $s>1/2$ or Lemma~\ref{smallphase} for $s\le1/2$ with this $Y$. By construction $b\ge0$ for either range of $s$. Since $q(0,y)\ge M$ on $|y|\le Y$, \eqref{firsttrap} gives both initial inequalities in $B_Y$, and $q\ge0$ gives them outside. The bounds $a\le\eta$ and $q\le M+1$ imply \eqref{strip}. By Lemma~\ref{outside}, both comparisons hold thereafter.

Since $E$ is integrable, $p(\tau)\to0$ by \eqref{ode}. Since $\|b(t,\cdot)\|_\infty\to0$, it follows from \eqref{qgoal} that for any $S\ge R$ we have
\[
 \limsup_{t\to\infty}\sup_{|x|\ge S}
 |U(t,x)-\phi(x_1-ct)|\le\|\phi'\|_\infty\eta+\sup_{|x|\ge S} h_R(x).
\]
Letting $\eta\downarrow0$ and $S\to\infty$ proves uniform recovery at spatial infinity for large positive times. If $U(t,\cdot)\to w$ locally uniformly, then the mild formula gives stationarity by bounded convergence and $w\ge v$ by Lemma~\ref{halflineinit}. On any compact set $\phi(x_1-ct)\to1$ uniformly. Since $v(x)\to1$ at infinity, we obtain the product limit.

If $v\equiv1$, the local lower estimate gives local convergence to one. For the other sufficient condition assume $U(t,x_*)\to1$. Set $V=1-U$. By the Lipschitz bound and comparison,
\[
 e^{-L}P_1 V(t-1,\cdot)\le V(t,\cdot)\le e^L P_1 V(t-1,\cdot)
 \quad\text{for }t>t_i+1 .
\]
Thus $\int_{\Omega} V(t-1,y)\,P_1(x_*,dy)\to0$ as $t\to\infty$. The measures $P_1(x,dy)$ have strictly positive densities, so the same convergence holds for each fixed $x$ by absolute continuity and $0\le V\le1$. It holds uniformly on compact sets by the gradient estimate for $P_1$ obtained by averaging \eqref{heatsecond} in \eqref{sub} and a finite covering. The upper bound proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{recovery}]
Apply Theorem~\ref{finite} to $u$ on $t\ge0$. By Lemma~\ref{spatial}, $D_u(0)=0$, and by \eqref{v} the local limit is $v$. This proves the first limit in \eqref{product}. To obtain the second, fix $\epsilon>0$. Choose $T$ so that the incoming error for $t\le-T$ and the error in the first limit for $t\ge T$ are both at most $\epsilon$. By Lemmas~\ref{farone} and \ref{spatial}, we can choose $R$ so that $1-v(x)\le\epsilon$ and $|u(t,x)-\phi(x_1-ct)|\le\epsilon$ for $|x|\ge R$ and $|t|\le T$. Thus the latter error is at most $2\epsilon$ for all $t$ on $|x|\ge R$.

On the same exterior set the end limits of $\phi$ now give the two estimates relative to $x_1=ct$, up to an error of $3\epsilon$. On the remaining compact set, $x_1-ct\to-\infty$ forces $t\to\infty$ and $x_1-ct\to\infty$ forces $t\to-\infty$. Hence \eqref{v} and \eqref{incoming} give the respective limits there. Letting $\epsilon\downarrow0$ completes the proof.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{levels}]
Choose $R>0$ with $K\subset B_R$. Every $x=(x_1,x')\in\Om$ is within a fixed intrinsic distance $C$ of a point $x_*=(x_1,x'_*)$ with $|x'_*|>R$. For $|x'|>R$ take $x'_*=x'$. Otherwise take a fixed $x'_*$ of length $2R$. When $|x_1|>R$ the straight segment suffices. On the remaining compact set a finite cover by balls and boundary charts gives a uniform bound by connectedness. Travelling parallel to $e_1$ from $x_*$ gives
\[
 |x_1-ct|\le d_\Omega(x,\Gamma_t)\le |x_1-ct|+C
 \quad\text{for }t\in\R,\ x\in\Om .
\]
The estimate also holds for $\Gamma_t\cap\Omega$, the common relative boundary in $\Omega$ of $\Omega\cap\{x_1<ct\}$ and $\Omega\cap\{x_1>ct\}$. For $x\in\Gamma_t$ the point $x_*$ has first coordinate $ct$. Given $r>C$, the continuous functions $q\mapsto d_\Omega(x,x_*\pm qe_1)$ are at most $r$ at $q=r-C$ and at least $r$ at $q=r$. Hence for each sign there is a $q_\pm\in[r-C,r]$ with
\[
 d_\Omega(x,x_*\pm q_\pm e_1)=r,\qquad
 d_\Omega(x_*\pm q_\pm e_1,\Gamma_t)=q_\pm .
\]
Both rays lie in $\Omega$, and their distances from $\Gamma_t\cap\Omega$ have the same values. Thus points on either side can be found at arbitrarily large depths uniformly along the interface. A line parallel to $e_1$ with $|x'|>R$ realises the distance $c|t-r|$ between the two sections at times $t,r$. The reverse inequality follows by projection onto the first coordinate. These observations and Theorem~\ref{recovery} give the transition front and speed assertions.

By Lemma~\ref{farone} and positivity, $\inf_{\Om} v>0$. Thus the two limits relative to the moving plane in Theorem~\ref{recovery}, divided by $v$, confine all the indicated levels to a strip of bounded width. Each level is attained on a line parallel to $e_1$ with $|x'|>R$, by continuity and the limits at the two ends of the line. We have
\[
 \sup_{x\in\Om}|u(t,x)/v(x)-\phi(x_1-ct)|\to0
       \quad\text{as }t\to\pm\infty .
\]
For positive times this follows from \eqref{product}. For negative times use \eqref{compactpast}, $v\to1$ at spatial infinity and the uniform smallness of the wave on each compact set. Given $\varepsilon>0$, the quantities $\phi(z_\alpha-\varepsilon)-\alpha$ and $\alpha-\phi(z_\alpha+\varepsilon)$ have positive minima on $I$. Thus all level points lie within the corresponding strip at large $|t|$, and every axial line has a level point in the strip. The strip is then disjoint from $K$, proving \eqref{frontloc}.

Finally the ratio converges to the wave as $|x|\to\infty$ uniformly in time by \eqref{product}. Strict time monotonicity and the two pointwise end limits give a unique crossing, and the same two inequalities locate it as claimed.
\end{proof}

\end{document}